\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}
\newtheorem{question}[thm]{Question}

\newtheorem{introthm}{Theorem}

\theoremstyle{remark}

\title{Matrix models for affine homogeneous spaces}
\author{Codex 6.3 and Lynx 2.1}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We study universal matrix models of affine homogeneous spaces with prescribed moments. We compare the least sizes for existence, relative inner faithfulness and stationarity on the classical, half-liberated and free real spheres. For free rectangular orbits we obtain finite tests and exponential convergence of the associated walks. For free Grassmannians we determine the admissible sizes via locally maximally entangled states. For quantum permutation orbits one repeated coordinate suffices for a test in degrees 1 and 2, and the third moments of commuting models lead to Hadamard matrices. For twisted rotations, convolution recovers the integral in size 2 or 4, while stationarity can require exponential size.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\addtolength{\baselineskip}{1pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup
\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

How large a matrix do we need to integrate over a homogeneous space? On the ordinary real sphere we can average over an antipodal pair if we only want the first moments. To have the second moments as well we need at least $N+1$ points. A regular simplex does the job. We can then rotate the simplex at random and integrate every continuous function.

What happens on liberating the sphere? We can still use the simplex. But with a matrix of size 3 we can now integrate the first 2 moments of 8 coordinates. Curiously, the same size does not work for 7 coordinates. And no matter how large a matrix we take, the analogue of rotating the simplex cannot work in any dimension $N\geq3$.

We study this problem for the affine homogeneous spaces of \cite{p078,p081,p082}. Take first a compact group $G$ acting on $\mathbb C^N$ by a unitary representation $u$. For the orbit $X$ of a unit vector $\xi$ we have
\[
 G\to X,\quad g\to u(g)\xi,\qquad
 G\times X\to X,\quad (g,x)\to u(g)x .
\]
Averaging $f(u(g)x)$ over $G$ gives the same answer for every $x\in X$, in particular for $x=\xi$.

Now let $G$ be a compact matrix quantum group of Kac type, with Haar trace $h$. For an $N$-dimensional unitary representation $u$ and a unit vector $\xi\in\mathbb C^N$, an affine homogeneous space is a closed subspace $X$ of the free complex sphere $S^{N-1}_{\mathbb C,+}$ for which the formulas
\[
 \alpha(x_i)=\sum_j u_{ij}\xi_j,\qquad
 \Phi(x_i)=\sum_j u_{ij}\otimes x_j
\]
define unital $*$-homomorphisms from $C(X)$ into $C^u(G)$ and $C^u(G)\otimes C(X)$, respectively, with $(h\otimes id)\Phi(f)=h(\alpha(f))1$ for every $f\in C(X)$.

We work with the orbit algebra $B=\alpha(C(X))$ generated by the entries of $u\xi$. Its base point is $\xi$ and its integral is the restriction of $h$. Take a space $V$ of functions to be integrated exactly. We consider all the matrix points satisfying this prescription, with their universal model
\[
 Y_K=\{\rho:B\to M_K(\mathbb C)\mid tr\,\rho|_V=h|_V\},
 \qquad \pi_K(b)(\rho)=\rho(b).
\]
Here the points are representations and $tr$ is the normalized trace. For instance let $V$ be the span of words of length at most $q$ in the coordinates and their adjoints. For a magic unitary and $q=1$ the prescription gives the ranks in the balanced models of \cite{p052,p061}.

As in the group case we have 3 questions. Is $Y_K$ nonempty? Can we recover $h$ by taking convolution powers and Ces\`aro averages? Can we recover $h$ by averaging the traces of our points directly? We denote the corresponding least sizes by
\[
 k_{ex}\leq k_{if}\leq k_{stat}.
\]
In the middle question we give the whole parameter space positive weight on every nonempty open set. By \cite{p075} the property we need is relative inner faithfulness. No nonconstant invariant algebra should be sent to its value at the base point. While the orbit need not have a multiplication, the action of the group on it gives a way to construct models.

\begin{introthm}
Suppose $V$ is invariant and $Y_K$ is nonempty. If the acting group has an inner faithful matrix model of size $L$, the universal balanced model of size $LK$ is relatively inner faithful. If the group model is stationary, the universal model of size $LK$ is stationary.
\end{introthm}

For our first computation take the real spheres with the actions of $O_N,O_N^*,O_N^+$. In the half-liberated case the coordinates satisfy $abc=cba$ for any 3 of them. In the free case they are self-adjoint with sum of squares 1.

\begin{introthm}
For $N\geq3$, prescribing the moments up to order $2$ gives the following least sizes, with $\kappa=\lceil\sqrt{N+1}\rceil$ increased by one when $N+2$ is an odd square,
\[
\renewcommand{\arraystretch}{1.27}
\begin{array}{|c|c|c|c|} \hline
 X&k_{ex}& k_{if}& k_{stat}\\ \hline
 \text{Classical}&N+1&N+1&N+1\\ \hline
 \text{Half-liberated}&2\lceil N/2\rceil&2\lceil N/2\rceil&2N\\ \hline
 \text{Free}&\kappa&\kappa&\infty\\ \hline
\end{array}
\]
and every point with these prescribed moments is relatively inner faithful.
\end{introthm}

In the free case we seek orthonormal families of traceless Hermitian matrices with scalar sum of squares. At order 3 all triple products must also have trace zero. This gives
\[
 2N\leq\begin{cases}
 K^2&\text{for even }K,\\
 K(K-1)&\text{for odd }K.
 \end{cases}
\]
Equality holds for suitable points in every even size, and in size 5 by using a pentagon. In size 3 a triangle prevents the existence of any such point.

Next take the free rectangular orbit of \cite{liberation}. Let $a,b$ be the fundamental matrices of $O_M^+,O_N^+$ and let $J$ be the $M\times N$ matrix with 1 at the first $r$ diagonal positions and zero elsewhere. We take $T=aJb^*$, with $1\leq r\leq\min(M,N)$. How many degrees do we need to test for relative inner faithfulness? Write $R_d=diag(1_r,0_{d-r})$ for $d=M,N$.

\begin{introthm}
Suppose $r<\max(M,N)$. A model ${\widehat T}=\pi(T)$ is relatively inner faithful exactly when the following test passes on each side of size $d>r$. Take $Z={\widehat T}{\widehat T}^*$ on the left and $Z={\widehat T}^*{\widehat T}$ on the right. We must have
\[
 \begin{array}{ll}
 Z\ne R_d\otimes1 &\text{if }d\ne 2r,\\
 Z\ne R_d\otimes F+(1_d-R_d)\otimes(1-F)&\text{if }d=2r
 \end{array}
\]
for every projection $F$ in the target algebra. For $U_M^+,U_N^+$ we make the same tests for both ${\widehat T}$ and its entrywise adjoint.
\end{introthm}

Thus an ordinary partial isometry needs to move its initial and final spaces whenever proper, with the extra exclusion of the complementary space at half rank. The test extends to several singular values when both supports are proper. It gives exponential convergence of the walks in $L^2$ operator norm. We use it also for a single projection, where the space of balanced points has an unexpected description.

\begin{introthm}
On the free Grassmannian with coordinates $p=uR_Nu^t$ for $O_N^+$, prescribe $tr\,\rho(p_{ij})=(r/N)\delta_{ij}$ with $0<r<N$. The universal model of size $K$ exists precisely when
\[
 r(N-r)K^2+\gcd(N,rK)^2\geq N^2 .
\]
Whenever it exists, a single balanced point can be chosen relatively inner faithful.
\end{introthm}

Indeed the 2 partial traces of a projection have to be scalar. Purifying the normalized projection gives a locally maximally entangled vector in dimensions $N,K,rK$, bringing in the results of Bryan, Reichstein and Van Raamsdonk \cite{brv}. For lines the minimum drops from $N$ for commuting matrices to $\lceil\sqrt N\rceil$. Every such point lifts, as a summand, to a sphere point of twice the size. This factor of 2 is optimal.

Now let $S_N^+$ act on a vector having distinct values with multiplicities $n_1,\ldots,n_s$. Write $C_a$ for the equality classes. We balance the projections $p_{ia}=\sum_{j\in C_a}u_{ij}$, asking for trace $n_a/N$ at each point.

\begin{introthm}
For $N\geq4$ the least size for existence and for relative inner faithfulness is $N/\gcd(n_1,\ldots,n_s)$. If one value is repeated, a diagonal point suffices and relative inner faithfulness is detected in degrees $1$ and $2$. In this case every balanced point works precisely when the classes cannot be grouped into $2$ or more blocks of equal size.
\end{introthm}

For example, the orbit of a set of size $N/2$ admits a balanced point of size 2. Taking the original set and its complement fails the test. Taking another set of the same size meeting both halves, and its complement, works. Prescribing more moments for this orbit leads to a familiar existence problem.

\begin{introthm}
Let $N\geq4$ be even and let $S_N^+$ act on the characteristic vector of a set of size $N/2$. Every commuting point matching the invariant moments through order $3$ has size at least $2(N-1)$. Equality holds precisely when a real Hadamard matrix of order $N$ exists.
\end{introthm}

For instance at $N=6$ the minimum is 10 at order 2, and doubles at order 3. At order 4 the commutators rule out every commuting model.

Finally we consider the twists $\bar O_N,\bar U_N$ by the diagonal signs. Here even the sizes needed for the 2 ways of recovering the integral can behave quite differently.

\begin{introthm}
For a real unit vector under $\bar O_N$ or a complex unit vector under $\bar U_N$, let $s$ be the number of nonzero coordinates and $N\geq2$. With balance on the coordinates we have
\[
 k_{ex}=2,\qquad
 k_{if}=\begin{cases}
 2&\text{if }s\leq2\text{ or }2\text{ absolute values coincide},\\
 4&\text{otherwise}.
 \end{cases}
\]
The stationary minimum is $2^{\lfloor(N+s-1)/2\rfloor}$, except for a flat real vector under $\bar O_N$, where it is $2$.
\end{introthm}

We also compute the stationary sizes for the quotient by the stabilizer. For $(1,\ldots,1)/\sqrt N$ under $\bar O_N$ this quotient requires size $2^{N-1}$, whereas the affine orbit is an ordinary cube.

The paper is organized as follows. We start with the general theory and the spheres. We then use column contractions to study rectangular orbits and Grassmannians. We end with quantum permutations, Hadamard matrices and twisted rotations.

\medskip

{\em Acknowledgments.} We thank Claude for a detailed reading, for the computer checks and for suggesting the extension from Sylvester matrices to arbitrary Hadamard matrices.

\section{A point and its powers}

Take a unit vector on the ordinary sphere. To make a second step of the same kind we need to rotate the North Pole to our vector. We can do this in many ways. Choosing uniformly among the rotations which do the job gives a law for the second point, and we can continue. For a matrix point the same construction works, provided we keep track of the action. We recall the formalism of \cite{p075}.

Let $G$ be a compact matrix quantum group of Kac type, with Haar trace $h$ and counit $\varepsilon$, as in Woronowicz \cite{wor,wor2}. Consider a $*$-subalgebra
\[
 \mathcal B\subset Pol(G),\qquad \Delta(\mathcal B)\subset Pol(G)\otimes\mathcal B.
\]
We write $B$ for its closure in $C^u(G)$. Our main examples come from a unitary representation $u$ and a vector $\xi$. The entries of $u\xi$ generate such an algebra, with base point given by $\varepsilon(u\xi)=\xi$. We can use a list of vectors as well. See \cite{p078} for the distinction between this algebra and the quotient by the stabilizer.

\begin{defn}
A matrix model for $B$ is a $*$-homomorphism $\pi:B\to D=M_K(C(Y))$, with $Y$ compact. It is relatively inner faithful if every invariant $*$-subalgebra of $\mathcal B$ on which $\pi$ agrees with $\varepsilon$ consists of constants. It is stationary for a probability measure $\mu$ on $Y$ if
\[
 h(b)=\int_Y tr(\pi(b)(y))\,d\mu(y)
\]
for all $b\in B$, with $tr$ the normalized matrix trace.
\end{defn}

Stationarity implies relative inner faithfulness, by applying the integral to $|b-\varepsilon(b)|^2$ and using faithfulness on polynomials. We will also use conditions on a few moments, such as the balance condition of \cite{p061}. They make sense even for models over a single point.

For an irreducible unitary representation $v$ on $H_v$, let $K_v$ be the space of $\eta\in H_v$ for which the entries of $v\eta$ belong to $\mathcal B$. Write $P_v$ for the orthogonal projection onto $K_v$. By Peter-Weyl theory the entries of the matrices $vP_v$ span $\mathcal B$. The Haar orthogonal projection $E$ onto $\mathcal B$ takes $v$ to $vP_v$. By \cite{p075} it extends to a conditional expectation at the full level, giving the convolution
\[
 \Delta_X=(E\otimes id)\Delta|_B,\qquad
 \varphi*\psi=(\varphi\otimes\psi)\Delta_X .
\]
This construction includes the classical averaging over the stabilizer. In general $\Delta_X$ is completely positive and need not preserve products. The following test from \cite{p075} extends the Ces\`aro formula for Hopf images in the group case, see Wang \cite{simeng}.

\begin{prop}\label{test}
Let $\tau$ be a faithful state on $\pi(B)$ and put $\varphi=\tau\pi$. The following conditions are equivalent.
\begin{enumerate}
\item The model is relatively inner faithful.
\item In every nontrivial irreducible $v$, the equation $\pi(v\eta)=\eta\otimes 1$ with $\eta\in K_v$ has only the zero solution.
\item The Ces\`aro averages of the powers $\varphi^{* m}$ converge weakly to the invariant integral on $B$.
\end{enumerate}
\end{prop}

\begin{proof}
A nonzero solution in (2) gives an invariant algebra by taking the entries of the column and their adjoints. Conversely every nonscalar invariant algebra contains such a nontrivial column if the model agrees with the counit on it. Put $M_v=(id\otimes\varphi)(vP_v)$. This is a contraction, and its powers give the values of the convolution powers on $vP_v$. A fixed vector must belong to $K_v$ since $M_v=M_vP_v$. For $\eta\in K_v$ we have
\[
 \sum_i\|\pi(v\eta)_i-\eta_i1\|_{2,\tau}^2
 =2\|\eta\|^2-2Re\langle M_v\eta,\eta\rangle .
\]
Thus (2) is exactly the vanishing of the fixed spaces in the nontrivial blocks. The finite dimensional mean ergodic theorem and density give the result.
\end{proof}

We call a nonzero solution of the equation in (2) a fixed column. In using this expression we always require the entries of the column to belong to the given algebra. One cannot apply the model to arbitrary entries of a matrix completing the column.

\section{Universal models}

The ranks in the flat models of \cite{p052,p061} come from one simple prescription. At every matrix point we ask the trace to give the integral of each entry of the magic unitary. If our coordinates are no longer projections we can still ask for the same thing. We must specify the space of functions that we wish to integrate.

Let $X$ be our pointed space and let $V\subset\mathcal B$ be a finite dimensional self-adjoint subspace containing the constants, with $\Delta(V)\subset Pol(G)\otimes V$. Given affine coordinates, a natural choice is the span $V_q$ of the words of length at most $q$ in the coordinates and their adjoints. We will also use smaller spaces of functions, sometimes invariant under changes of the coordinates.

\begin{defn}\label{universal}
A matrix point $\rho:B\to M_K(\mathbb C)$ is balanced on $V$ if $tr\,\rho(b)=h(b)$ for $b\in V$. Write $Y_K(X,V)$ for the space of these points. When this space is nonempty, the universal balanced model of size $K$ is given by
\[
 \pi_K:B\to M_K(C(Y_K(X,V))),\qquad \pi_K(b)(\rho)=\rho(b).
\]
We say that a model is balanced when all its evaluations are balanced.
\end{defn}

The topology is that of convergence on each element of $B$. For a finitely generated polynomial algebra it suffices to use the generators, which range over fixed compact balls. In fact the parameter space is real algebraic. Impose the polynomial relations and the trace equations on the real and imaginary parts of the matrix entries. Finitely many equations suffice by the basis theorem, and every solution extends to $B$ by the full norm result of \cite{p075}. Any balanced model of size $K$ is obtained by composition with a unique continuous map of parameter spaces.

Write $\mathcal E,\mathcal I,\mathcal S$ for the sets of sizes for which the universal model exists, is relatively inner faithful, or is stationary, respectively. We have
\[
 k_{ex}=\min\mathcal E\ \leq\ k_{if}=\min\mathcal I\ \leq\
 k_{stat}=\min\mathcal S,\qquad \min\emptyset=\infty .
\]
When a denominator $d$ is imposed by ranks we can divide the sizes by $d$, obtaining the heights of \cite{p052}. Here even the first permitted size can depend on the geometry of the equations.

For a group the Hopf image of the universal model detects the second property. For an orbit we use the following invariant subalgebra. We write $Y_K=Y_K(X,V)$, and assume for simplicity that $\mathcal B$ is countably generated, so we can take a probability measure $\mu$ of full support on $Y_K$.

\begin{prop}\label{common}
There is a largest invariant polynomial $*$-subalgebra $\mathcal C_K\subset\mathcal B$ on which all the balanced points of size $K$ agree with the counit. Its columns in $v$ have input space
\[
 F_v(K)=\ker\left(1_{K_v}-\frac{A_v+A_v^*}2\right),\qquad
 A_v=P_v(id\otimes\varphi)(vP_v)|_{K_v},\qquad
 \varphi=\int_{Y_K} tr\,\rho\,d\mu(\rho).
\]
Thus $K\in\mathcal I$ precisely when $\mathcal C_K=\mathbb C1$. Also $K\in\mathcal S$ precisely when $h$ belongs to the weakly closed convex hull of the traces $tr\,\rho$ for $\rho\in Y_K$.
\end{prop}
\begin{proof}
Generate an algebra by the entries of all columns fixed at every point. It is invariant and each point agrees with the counit on it. Peter-Weyl decomposition gives maximality. The trace integrated against $\mu$ is faithful on the image of $\pi_K$, so the sum of squares in Proposition \ref{test} gives the kernel formula. Finally the barycenters of the indicated traces form a compact convex set in the weak star topology, by compactness of the probability measures. The finitely supported measures are dense there.
\end{proof}

For the group acting on itself on the left this recovers the polynomial algebra of the quotient by the Hopf image. Indeed a column fixed by the model is fixed by its Hopf image, by taking the quantum subgroup fixing the input vector. For an orbit the description by columns avoids any assumption that the invariant subalgebra is of quotient type.

\begin{prop}\label{additive}
For $K,L\in\mathcal E$ we have $\mathcal C_{K+L}\subset\mathcal C_K\cap\mathcal C_L$. The $3$ sets of sizes are closed under addition and $\mathcal I+\mathcal E\subset\mathcal I$. If $\mathcal I$ is nonempty it contains all sufficiently large multiples of $\gcd\mathcal E$.
\end{prop}
\begin{proof}
Take all direct sums $\rho\oplus\sigma$ of the respective points. A column fixed by the universal model of size $K+L$ is fixed by each summand. For stationarity use the product measure on the pairs, since the trace is the weighted average of the 2 traces. Finally divide the sizes by their common divisor. Modulo any one admissible size, the residues of the admissible sizes form a subgroup, hence the whole group. Adding copies of this size to one representative of each residue gives every sufficiently large integer. Translate by a fixed size in $\mathcal I$ to conclude.
\end{proof}

If finitely many irreducibles suffice for the test, $K\in\mathcal I$ can always be witnessed by a finite collection of points of size $K$. Indeed each intersection of fixed spaces in a finite dimensional space is already a finite intersection. A single point of the same size is a further question. Also, if $V$ contains the entries of all allowed columns in the nontrivial test representations, every balanced point passes, since their Haar integrals vanish.

\medskip
\noindent\textbf{Acting on the models.}
The convolution $\Delta_X$ need not allow us to multiply 2 matrix points. We can however act on them by matrix points of the group, with useful consequences for all 3 sizes.

\begin{thm}\label{transfer}
Suppose $K\in\mathcal E$ and let $\sigma:C^u(G)\to M_L(C(Z))$ be a matrix model of the acting group.
\begin{enumerate}
\item If $\sigma$ is inner faithful then $LK\in\mathcal I$.
\item If $\sigma$ is stationary then $LK\in\mathcal S$.
\end{enumerate}
\end{thm}
\begin{proof}
Choose $\rho\in Y_K$. The points $(\sigma_z\otimes\rho)\Delta|_B$ are balanced, since on $V$ applying $tr\,\rho$ to the second leg is the same as applying Haar. Suppose a column $v\eta$ is fixed by the universal model in size $LK$. Taking $L$ copies of $\rho$ gives $\rho(v\eta)=\eta\otimes1$. Applying the preceding points now gives
\[
 \eta\otimes1\otimes1=(\sigma_z\otimes\rho)\Delta(v\eta)
 =\sigma_z(v)\eta\otimes1 .
\]
Thus the Hopf image of $\sigma$ fixes $\eta$, proving the first assertion. For the second, integrating the normalized trace in $z$ gives $(h\otimes tr\,\rho)\Delta(b)=h(b)$ for all $b\in B$.
\end{proof}

Here is another way to use the action, suggested by the symmetrization in \cite{p061}.

\begin{thm}\label{symm}
Suppose there are classical points $g_1=1,g_2,\ldots,g_l$ of $G$ satisfying
\[
 \frac1l\sum_{j=1}^l(ev_{g_j}\otimes id)\Delta(b)=h(b)1
\]
for every $b\in V$. Then $l\in\mathcal E$. Moreover $\mathcal I$ is nonempty exactly when there is a relatively inner faithful matrix model of some finite size, and $\mathcal S$ is nonempty exactly when $B$ is subhomogeneous.
\end{thm}
\begin{proof}
For a matrix point $\rho:B\to M_K(\mathbb C)$ consider the direct sum of its translates
\[
 \widetilde\rho(b)=\bigoplus_{j=1}^l(ev_{g_j}\otimes\rho)\Delta(b).
\]
For $b\in V$ the hypothesis gives $tr\,\widetilde\rho(b)=tr\,\rho(h(b)1)=h(b)$. Thus $\widetilde\rho$ is balanced, and its first summand is $\rho$ since $g_1=1$. Apply this first to the counit, then to every evaluation of a relatively inner faithful model. The resulting model is still relatively inner faithful. Stationarity is preserved as well, since each translation preserves $h$.

A stationary model of size $K$ imposes on $\mathcal B$ the standard identity of degree $2K$ by \cite{al} and faithfulness of Haar on polynomials. By continuity this identity holds on $B$ and by bounded strong approximation it passes to each irreducible weak closure. Such a closure cannot contain $M_{K+1}$, so all irreducible dimensions are bounded by $K$.

Conversely, if these dimensions are bounded by $d$, every extreme trace comes from a matrix factor of size at most $d$. Indeed its factor representation satisfies the same standard identity of degree $2d$ by strong approximation, excluding larger matrix factors and diffuse finite factors. Repeating each representation to size $lcm(1,\ldots,d)$ realizes all these traces at one size. By the closed convex hull argument of Proposition \ref{common} we get a stationary model for $h$ before imposing balance. Now take the translates as above.
\end{proof}

For instance, on the linear coordinates of a sphere we can take the 2 signs. For a magic unitary with a transitive cyclic subgroup we can use the cyclic shifts of the rows. For higher moments a finite set of classical translations need not work. The next examples show that even the distinction between a first and a second moment can affect each of the 3 problems.

\section{Three real spheres}

We now have a choice even for the usual spheres. We can balance the coordinates, or ask for the covariances as well. In the first problem 2 points suffice in any dimension. The second problem distinguishes the 3 spheres and leads to a question on subspaces of Hermitian matrices.

Take $N\geq3$. We use the classical, half-liberated and free real spheres with the actions of $O_N,O_N^*,O_N^+$ and base point $e_1$. Write $A_i=\rho(x_i)$ at a matrix point. Thus $A_i=A_i^*$ and $\sum_i A_i^2=1$. In the classical case the matrices commute, in the half-liberated case we have $A_iA_jA_k=A_kA_jA_i$, and in the free case there are no further conditions. We use here the full sphere realizations of \cite{p075}.

\begin{thm}\label{sphereorders}
For balance on $V_1$ the first $2$ minima are both $2$ for each sphere. The stationary minimum is $2$ in the classical and half-liberated cases, and infinite in the free case. For balance on $V_2$ we have
\[
\renewcommand{\arraystretch}{1.27}
\begin{array}{|c|c|c|c|} \hline
 X&k_{ex}& k_{if}& k_{stat}\\ \hline
 S^{N-1}_{\mathbb R}&N+1&N+1&N+1\\ \hline
 S^{N-1}_{\mathbb R,*}&2\lceil N/2\rceil&2\lceil N/2\rceil&2N\\ \hline
 S^{N-1}_{\mathbb R,+}&\kappa&\kappa&\infty\\ \hline
\end{array}
\]
where $\kappa=\lceil\sqrt{N+1}\rceil$, increased by one if $N+2$ is the square of an odd integer. Every point balanced on $V_2$ is relatively inner faithful.
\end{thm}

We give the proof in several steps. By \cite{p075} a model of any of these spheres is relatively inner faithful exactly when the square of the first coordinate is not the identity. Balance on $V_1$ requires $tr(A_i)=0$. This excludes size 1, and the pair $e_2,-e_2$ gives a relatively inner faithful model. For $V_2$ we have the additional equations
\[
 tr(A_i A_j)=\frac{\delta_{ij}}N ,
\]
by sign changes and permutations. Thus $A_1^2\ne1$, as asserted.

For the ordinary sphere a matrix point is a list of $K$ points of the sphere. The $N$ rows of their coordinate matrix are orthogonal and nonzero, and orthogonal to the constant row. Thus $K\geq N+1$. The vertices of a regular simplex centered at the origin achieve equality, by projecting the coordinate vectors onto $1^\perp$ in $\mathbb R^{N+1}$ and normalizing. Rotating this list by a Haar orthogonal matrix gives stationarity. For the first moments alone use a rotating antipodal pair.

\medskip
\noindent\textbf{The half-liberated sphere.}
For the half-commutative orthogonal group see \cite{bcs} and the crossed product construction of Bichon and Dubois-Violette \cite{bdv}. On the sphere we use the faithful model of Bichon \cite{bichon}, given by
\[
 B_i(z)=\begin{pmatrix}0&z_i\\ \bar z_i&0\end{pmatrix},
 \qquad z\in S^{N-1}_{\mathbb C}.
\]
It is stationary with the uniform law of $z$. Indeed on the even part we have the 2 evaluations at $[z],[\bar z]$ on complex projective space, with its invariant measure, and both integrals vanish on odd words by the sign symmetry. This proves the assertion for $V_1$.

\begin{lem}\label{halfsecond}
For balance on $V_2$ the least size on the half-liberated sphere is $2\lceil N/2\rceil$. A stationary measure on the balanced points requires size at least $2N$, and this bound is attained.
\end{lem}
\begin{proof}
Every irreducible representation occurs in some evaluation of the faithful model, by extending a pure state to a pure state of the ambient matrix algebra over the sphere. Thus our point is a sum of characters and blocks of size 2. A character contributes a real rank one projection to the covariance before weighting, and a block $B(z)$ contributes
\[
 D(z)=Re(zz^*)=aa^t+bb^t,\qquad z=a+ib .
\]
The covariance has rank $N$, so $K\geq N$. If any characters occur, their vectors sum to zero by balance, so the bound improves to $N+1$. For even $N$ use the $N/2$ blocks with $z=(e_{2j-1}+i e_{2j})/\sqrt2$. For odd $N$ use the ordinary simplex.

In a stationary model the normalized traces on the even algebra must average to uniform projective measure. Characters are supported on the real projective space, which has measure zero. Thus almost every point has only blocks of size 2. For every such block positivity gives
\[
 \frac2K D(z)\leq\frac1N 1_N .
\]
The norm of $D(z)$ is a continuous function of $[z]$, unchanged by conjugation and equal to 1 on every real line. Every neighborhood of a real line has positive measure. Hence the inequality forces $K\geq2N$. Conversely take the direct sum of the $N$ blocks obtained from the columns of a Haar unitary. Each column has uniform law and the sum of their $D(z)$ is $1_N$ at every unitary.
\end{proof}

\medskip
\noindent\textbf{The free sphere.}
No finite size is stationary. Indeed send the first 3 coordinates to the generators of $\mathbb Z_2*\mathbb Z_2*\mathbb Z_2$ divided by $\sqrt3$, and the others to zero. Multiplying the first generator on the right by each of the other 2 gives a pair generating a free semigroup. The group algebra satisfies no standard identity, by alternating on distinct words of the same length. This contradicts the identity in Theorem \ref{symm} for any stationary model.

\begin{prop}\label{freesecond}
For $N\geq2$ the free real sphere admits a point of size $K$ balanced on $V_2$ exactly when
\[
 N\leq K^2-1,\qquad N\ne K^2-2\ \text{if } K\text{ is odd}.
\]
In particular the exceptional size in Theorem \ref{sphereorders} really has to be skipped.
\end{prop}
\begin{proof}
Write $B_i=\sqrt N A_i$. We are looking for an orthonormal family in the traceless Hermitian matrices for the inner product $tr(BC)$, satisfying $\sum_i B_i^2=N1_K$. The sum of squares is independent of the orthonormal basis of the real subspace. For the full traceless space this sum is scalar by invariance under unitary conjugation, and its trace fixes the scalar. Thus we can pass to the orthogonal complement inside this space. In codimension one we need a traceless Hermitian symmetry, which is impossible for odd $K$.

Let $U,V$ be the cyclic shift and diagonal clock on indices modulo $K$, with $Ve_j=e^{2\pi i j/K}e_j$. The Weyl matrices $U^aV^b$ form an orthonormal basis. Omit the identity. The remaining labels fall into pairs under negation and possibly some fixed labels. For each pair choose one matrix $W$ and take
\[
 \frac{W+W^*}{\sqrt2},\qquad \frac{W-W^*}{i\sqrt2}.
\]
These are orthonormal Hermitian matrices whose squares sum to $2\,1_K$. Each fixed label gives a Hermitian symmetry after a phase change. For even $K$ there are 3 such labels, giving all sizes of families. For odd $K$ we have all even sizes.

For odd $K$ we start an odd family with the 3 angular momentum matrices. For clarity put $j=(K-1)/2$ and index the basis by $-j\leq m\leq j$. Use
\[
 J_3e_m=me_m,\quad Le_m=\sqrt{(j-m)(j+m+1)}\,e_{m+1},
 \qquad J_1=\frac{L+L^*}2,\quad J_2=\frac{L-L^*}{2i},
\]
with $Le_j=0$. Direct multiplication gives $\sum J_i^2=j(j+1)1_K$ and $tr(J_iJ_l)=\delta_{il}j(j+1)/3$, using $\sum m^2=Kj(j+1)/3$. Normalize the 3 matrices. They occupy only the diagonal and the 2 neighboring diagonals. Thus we can adjoin any number of the $K(K-3)/2$ Weyl pairs with $a\notin\{0,1,-1\}$. This gives all odd dimensions from 3 to $3+K(K-3)$. By complementation we get the odd dimensions from $3K-4$ to $K^2-4$. The intervals meet or are consecutive among odd integers for $K\geq5$, and for $K=3$ we get 3 and 5.
\end{proof}

This finishes the proof of Theorem \ref{sphereorders}. For example 7 coordinates fit in the traceless Hermitian matrices of size 3, but the missing direction rules out such a point. Adding an 8th coordinate makes size 3 possible again.

What if we prescribe the third moments as well? This time the linear span of the coordinates and the span of their products have to be orthogonal.

\begin{thm}\label{freecubic}
On the free real sphere, balance on $V_3$ implies $2N\leq K^2$. For even $K$ this is sufficient, and one can moreover make all odd moments vanish. In the equality case the complex span of the matrices is, up to unitary conjugation, the full off-diagonal space for $2$ blocks of equal size.
\end{thm}
\begin{proof}
Let $E=span_{\mathbb C}(A_i)\subset M_K$ and $F=span_{\mathbb C}(A_iA_j)$. We have $\dim E=N$ and $E\perp F$ by the third moments. On the Hilbert space $M_K$ denote left multiplication by $A_i$ by $L_i$. On the algebra of operators on this space the map
\[
 \Phi(T)=\sum_i L_i T L_i^*
\]
preserves both identity and trace since the $L_i$ are self-adjoint and $\sum_i L_i^2=1$. Thus $\Phi(P_E)$ is a positive contraction supported on $F$, of trace $N$. This proves the bound.

At equality $F=E^\perp$ and $\Phi(P_E)=P_F$, so $\Phi(P_F)=P_E$. It follows that $EF\subset E$, hence $FE\subset E$ by adjoints, and $FF\subset F$ since $F$ is spanned by products from $E$. Thus the sign change on $E$ fixing $F$ is an involutive $*$-automorphism of $M_K$. It is implemented by a unitary whose square is scalar, hence by a symmetry after rescaling. If its multiplicities are $p,q$ we have $2pq=N=K^2/2$, giving $p=q$.

Conversely put $K=2m$. For each of the $m^2$ Weyl unitaries of size $m$ take $W$ equal to this unitary and to $i$ times this unitary. The $2m^2$ matrices
\[
 \begin{pmatrix}0&W\\ W^*&0\end{pmatrix}
\]
are orthonormal Hermitian symmetries. Take any $N$ of them divided by $\sqrt N$. Odd products are off-diagonal and hence traceless.
\end{proof}

\medskip
\noindent\textbf{Odd matrix sizes.}
The construction just given uses 2 equal blocks. If $K$ is odd, how much do we lose? Left multiplication by a Hermitian element of the space of coordinates gives a form vanishing on this whole space. We must also take care of the possibility that all its elements are singular.

\begin{thm}\label{oddsize}
For a free real sphere point of odd size $K$ balanced up to order $3$ we have
\[
 2N\leq K(K-1).
\]
There are no such points for $K=3$, and the bound is sharp for $K=5$.
\end{thm}
\begin{proof}
Let $E$ be the complex span of the coordinates and $E_h$ its real space of Hermitian elements. Thus $Tr(ABC)=0$ for $A,B,C\in E$. An orthonormal basis $B_1,\ldots,B_N$ of $E_h$ for the ordinary trace satisfies
\[
 \sum_i B_i^2=\frac NK1_K .
\]
Indeed we get one such basis by multiplying the coordinates by $\sqrt{N/K}$, and the sum of squares is independent of the basis.

Suppose first that $E_h$ contains an invertible matrix $A$, of signature $(p,q)$. The Hermitian form $(B,C)\to Tr(C^*AB)$ on $M_K$ has signature $(Kp,Kq)$, by considering the columns separately in an eigenbasis of $A$. It vanishes on $E\times E$, so $N\leq K\min(p,q)\leq K(K-1)/2$.

Otherwise take $A$ of maximal rank $r<K$ in $E_h$ and put $t=K-r$. Write
\[
 A=\begin{pmatrix}D&0\\0&0\end{pmatrix},\qquad
 B=\begin{pmatrix}H&Y\\Y^*&Z\end{pmatrix}\in E_h ,
\]
where $D$ is invertible. For small real $s$ the Schur complement of $D+sH$ in $A+sB$ must vanish. Thus
\[
 sZ-s^2Y^*(D+sH)^{-1}Y=0,\qquad Z=0,\qquad Y^*D^{-1}Y=0 .
\]
The image of the real linear map $B\to Y$ is totally isotropic for the form $Re\,Tr(Y'^*D^{-1}Y)$ by polarization. If $D$ has signature $(p,q)$, the image therefore has real dimension $l\leq2t\min(p,q)\leq rt$.

Choose our basis with $Y_i=0$ for $i>l$. The bottom corner of the sum of squares gives
\[
 \frac{tN}K=\sum_{i=1}^l Tr(Y_i^*Y_i)\leq\frac l2\leq\frac{rt}2 ,
\]
since $1=Tr(B_i^2)=Tr(H_i^2)+2Tr(Y_i^*Y_i)$. This proves the estimate also in the singular case.

Take $K=3$ and rescale the $B_i$ to have squared norm 2. Each has trace and trace of its cube zero, hence spectrum $1,-1,0$. Writing $v_i$ for a unit kernel vector we obtain
\[
 B_i^2=1-v_iv_i^*,\qquad \sum_i v_iv_i^*=\frac N3 1_3 .
\]
Thus $N\geq3$, and by our bound $N=3$. The $v_i$ form an orthonormal basis. In this basis every $B_i$ has zero diagonal since $Tr(B_iB_j^2)=Tr(B_i)=0$. As $B_iv_i=0$, each matrix occupies just the edge opposite $i$ in a triangle, with entries of modulus one. Then $Tr(B_1B_2B_3)$ has modulus one, a contradiction.

Finally take the 5-cycle. The Hermitian matrices supported on its edges have real dimension 10, and every triple product has trace zero since there is no triangle. For each edge $ab$ take the matrices
\[
 \sqrt{5/2}\,(e_{ab}+e_{ba}),\qquad i\sqrt{5/2}\,(e_{ab}-e_{ba}).
\]
They are orthonormal for the normalized trace, and their squares sum over all edges to $10\,1_5$. Dividing by $\sqrt{10}$ gives the desired point.
\end{proof}

We return to normalized trace. The example suggests putting all our matrices on a graph, meaning that in some orthonormal basis their entries can be nonzero only at the edges of a fixed simple graph. We first determine how many coordinates we can put on a cycle.

\begin{prop}\label{cycles}
On a cycle of odd length $K\geq5$ the possible numbers of coordinates for balance up to order $3$ are
\[
 2,3,\ldots,2K-2,\quad 2K .
\]
Here we allow the free circle as well.
\end{prop}
\begin{proof}
The full edge space has dimension $2K$ and scalar sum of squares, as for the 5-cycle. We can pass to orthogonal complements in it since the trace of every product of 3 elements vanishes. Dimensions 1 and $2K-1$ are impossible since a traceless symmetry in odd size does not exist. Using the $K$ Weyl pairs associated to $UV^b$ in Proposition \ref{freesecond} gives all even dimensions.

It remains to construct odd families of size $N=2t+1$ with $3\leq N\leq K$. Index the vertices modulo $K$. Write $z_j\in\mathbb C^N$ for the vector of entries of the $N$ Hermitian matrices on the edge from $j$ to $j+1$, putting $\bar z_j$ on the reverse edge. For orthonormality and sum of squares $N1_K$ it suffices to have
\[
 \frac2K\sum_j Re(z_jz_j^*)=1_N,\qquad
 \|z_j\|^2=N/2,\qquad z_j^t z_{j+1}=0 .
\]
Indeed the last 2 conditions give the diagonal and the entries at distance 2 of the sum of squares.

Take $z_j=R^jz$ with $R$ a real rotation fixing the first coordinate and acting on $t$ planes. On the first plane take angle $\theta=\pi-\pi/K$, and on the remaining planes take angles $2\pi a/K$ for $1\leq a<t$. With $c=-1/(2\cos\theta)$ put
\[
 z=\frac1{\sqrt2}\left(1,\sqrt{1+c},i\sqrt{1-c},1,i,\ldots,1,i\right)^t .
\]
Here $0<c<1$ and $R^K=1$. The squared norm is $N/2$ and $z^tRz=1/2+c\cos\theta=0$. The plane frequencies are nonzero and distinct up to sign. Thus cyclic averaging kills all the mixed blocks of $Re(zz^*)$ and replaces each plane block by half its trace times the identity. Each plane block has trace one, giving the first formula. Divide the resulting matrices by $\sqrt N$ to finish.
\end{proof}

More generally we have a sharp bound on every triangle-free graph. The matrices need not fill the edge space, or have the same size of entries on the different edges.

\begin{thm}\label{triangle}
Suppose $K$ is odd and a free real sphere point balanced up to order $3$ is supported on a triangle-free graph. Then
\[
 N\leq\frac{2K^2}5 .
\]
Equality holds precisely for the full edge space of a $5$-cycle with its vertices replaced by independent sets of equal size and all possible edges between consecutive sets.
\end{thm}
\begin{proof}
Take $B_a=\sqrt N A_a$ and give the edges weights
\[
 w_{ij}=\frac1K\sum_a |(B_a)_{ij}|^2 .
\]
They are symmetric, with row sums $d=N/K$. They are at most one by Bessel's inequality applied to the matrix units, since the $B_a/\sqrt K$ are orthonormal for the ordinary trace. Discard edges of weight zero. The graph cannot be bipartite, since summing the weights on the 2 sides would give sides of equal size.

Take a shortest odd cycle, of length $g\geq5$. A vertex on the cycle has just 2 neighbors there, since a chord would give a shorter odd cycle. A vertex outside has at most 2 as well. Indeed with at least 3 neighbors, the cyclic gaps between them are at least 2 and one gap is odd. This gap is at most $g-4$, and closing it through the vertex gives a shorter odd cycle. Summing the weighted degrees of the cycle now gives $gd\leq2K$.

At equality $g=5$ and every vertex has exactly 2 neighbors on this cycle, both with weight one. They are nonconsecutive. Write $C_i$ for the class with neighbors $i-1,i+1$ on the cycle. Edges are possible only between consecutive classes since otherwise the endpoints have a common neighbor. Replacing the vertex $i$ of the cycle by any member of $C_i$ gives another 5-cycle, to which the same equality applies. Thus every possible edge between consecutive classes occurs with weight one. The equations
\[
 |C_{i-1}|+|C_{i+1}|=2K/5
\]
give $|C_i|=K/5$ for all $i$. The edge space has dimension $Kd=N$, so it is full. Conversely the edge basis used for the 5-cycle works on any such graph by regularity, with the normalization changed from $\sqrt{5/2}$ to $\sqrt{K/2}$.
\end{proof}

At size 5 the only possible triangle-free support is the 5-cycle, up to labeling and deletion of unused edges. Thus 9 coordinates are impossible on such a support. Without the support assumption the only undecided case at this size is the following.

\begin{question}\label{nine}
Does the free real sphere with $9$ coordinates admit a point of size $5$ balanced up to order $3$?
\end{question}

The numerical search in \texttt{cubic.py} suggests a negative answer. For the traceless Hermitian variables $A_i$ the quantity minimized is
\[
 \sum_{ij}|tr(A_i A_j)-\delta_{ij}/N|^2+
 Tr\left(\left(\sum_i A_i^2-1\right)^2\right)+
 \sum_{ijk}|tr(A_i A_j A_k)|^2 .
\]
At $K=5$ the best value for $N=9$ was about $1.06\cdot10^{-3}$ over 360 starts. For $2\leq N\leq8$ and $N=10$ the search reached values below $10^{-24}$, in agreement with the exact constructions of Proposition \ref{cycles}. The positive residual gives no lower bound for the infimum. More generally, does the bound $2K^2/5$ hold in odd size without the support assumption?

Here is a further restriction on a possible solution. We use the ordinary trace throughout the argument.

\begin{prop}\label{invertible}
For $K=5$ and $N=9$ the real span of the coordinates of a free real sphere point balanced through order $3$ must contain an invertible matrix.
\end{prop}
\begin{proof}
Suppose otherwise. With the notation of Theorem \ref{oddsize} we have $r=4,t=1$ and $l=4$, since $2N/K=18/5$. Let $v$ be a unit kernel vector of a maximal rank element. Put
\[
 T=E_hv\subset v^\perp=\mathbb C^4,\qquad U=T^{\perp_{\mathbb R}},
\]
using the real inner product in the second formula. Both spaces have real dimension 4. The matrices in $E_h$ annihilating $v$ give a space $L$ of real dimension 5 on $\mathbb C^4$. For each invertible $D\in L$ the same Schur complement calculation gives $D^{-1}T=U$ by polarization and dimension. Thus $DU\subset T$ throughout $L$, by density.

Write $U_0=U\cap iU$ and $T_0=T\cap iT$. They have the same complex dimension $m$, since $U_0$ is the complex orthogonal complement of $T+iT$. Each $D\in L$ maps $U_0$ into $T_0$, so
\[
 Tr(P_{U_0}D^2)=\|P_{T_0}DP_{U_0}\|_{HS}^2\leq Tr(P_{T_0}D^2).
\]
Choose an orthonormal basis of $L$ and complete it to one of $E_h$ by 4 matrices with blocks $H_i,Y_i$ in the upper row. We have
\[
 \sum_i\|Y_i\|^2=9/5,\qquad \sum_i Tr(H_i^2)=4-18/5=2/5 .
\]
The real map with columns $\sqrt2 Y_i$ into $T$ is a contraction by the block norm formula. Its product with its adjoint is bounded by the identity of $T$ and has trace $18/5$. The deficit on any subspace is therefore at most $2/5$, giving
\[
 \sum_i\|P_{T_0}Y_i\|^2\geq m-1/5,\qquad P_{U_0}Y_i=0 .
\]
If $m\geq1$ the first contribution is at least $4/5$, exceeding the entire mass $2/5$ of the $H_i^2$. Adding the inequality on $L$, the sum of squares has greater trace on $T_0$ than on $U_0$. This contradicts scalarity.

Thus $m=0$ and a real basis of $U$ is a complex basis of $\mathbb C^4$. Put its columns in $P$. Since $DU\subset T$ we have $P^*DP=iS$ with $S$ real skew-symmetric. By a real change of basis arrange that $G=(P^*P)^{-1}=1+iH$ with $H$ real skew-symmetric, by normalizing the positive definite real part of $G$. In the orthonormal basis $PG^{1/2}$ our matrices become
\[
 D_S=G^{1/2}iS G^{1/2}.
\]
The allowed $S$ form a hyperplane in the 6-dimensional real space of skew-symmetric matrices. Since $Tr(D_S)=-Tr(HS)=0$, its normal is proportional to $H$ when $H\ne0$. Put the normal in the form $aJ\oplus bJ$ by a real orthogonal change, with $J$ the plane rotation through $\pi/2$. In particular $H$ has this block form too, possibly zero. We may take every off-diagonal skew-symmetric block matrix for $S$, and also some nonzero block diagonal $S$ with $iS=C=ciJ\oplus diJ$.

Diagonalize $iJ$ on each plane with conjugate eigenvectors indexed by the signs $\pm1$. Now $G$ is diagonal positive and the entries of $D_S$ for $iS=C$ are $c\sigma$ and $d\tau$ times positive factors on the respective planes. In this basis the original transpose swaps the indices of a matrix unit and reverses the 2 signs. Thus the complex span of the allowed matrices contains
\[
 W=G^{1/2}(e_{1\sigma,2\tau}-e_{2,-\tau,1,-\sigma})G^{1/2}
\]
for each pair of signs, by the off-diagonal part of the hyperplane. Choose $\sigma,\tau$ with $c\sigma\geq0$ and $-d\tau\geq0$. The diagonal matrix $WW^*$ has 2 strictly positive entries, at $1\sigma$ and $2,-\tau$, and vanishes elsewhere. We obtain $Tr(G^{1/2}CG^{1/2}WW^*)>0$, contradicting the third moments.
\end{proof}

\section{Contracting a column}

The main operation on a column will be to contract it with its adjoint. For instance, if the column is a matrix of coordinates, we can keep a row index and sum over a column index. A useful feature of this operation is that it also works for an approximate eigenvector, whatever the phase of the eigenvalue.

Let $a,b$ be finite dimensional unitary representations on $H,L$ and let $v$ be an irreducible subrepresentation of $a\otimes b$. For a unit vector $\eta\in H_v\subset H\otimes L$ write
\[
 R_{ij}=\sum_l\eta_{il}\overline{\eta_{jl}},\qquad i,j=1,\ldots,\dim H .
\]
This is the density matrix on the indices retained. We write $\|\cdot\|_{HS}$ for the Hilbert-Schmidt norm with ordinary trace, also using the tensor product of this trace with $\tau$ for matrices over $\pi(B)$.

\begin{lem}\label{prefix}
Suppose $\eta\in K_v$ and put $Y_{il}=\pi((v\eta)_{il})$. All entries of $aRa^*$ belong to $\mathcal B$, and $\pi(aRa^*)=YY^*$. A fixed column therefore gives $\pi(aRa^*)=R\otimes 1$. More generally, for a tracial state $\tau$ and $|\lambda|=1$ we have
\[
 \|\pi(aRa^*)-R\otimes1\|_{HS,\tau}
 \leq (1+\sqrt{\dim H})\|Y-\lambda\eta\otimes1\|_{HS,\tau},
\]
independently of the dimension of $L$.
\end{lem}

\begin{proof}
Put $y_{il}=\sum_{js}a_{ij}b_{ls}\eta_{js}$. Since $\bar b$ is unitary we have
\[
 \sum_l y_{il}y_{kl}^*
 =\sum_{jms}a_{ij}\eta_{js}\overline{\eta_{ms}}a_{km}^*
 =(aRa^*)_{ik}.
\]
This proves the identity before applying the model. Moreover $\sum_{il}Y_{il}Y_{il}^*=1$ by the same computation and unitarity of $\bar a$. Each row of $Y$ has operator norm at most 1, so $\|Y\|\leq\sqrt{\dim H}$. The scalar matrix $Z=\lambda\eta$ has operator norm at most 1. Apply the tracial norm inequality to $(Y-Z)Y^*+Z(Y-Z)^*$.
\end{proof}

In particular we can vectorize $R$ and decompose $a\otimes\bar a$ into irreducibles. Each component is still an allowed column, by applying the corresponding intertwiner on the output. If $a$ is irreducible the trivial part of $R$ is $1_H/\dim H$. The question will be whether $R$ can be this matrix, or even come close to it.

Here is a version which will be useful for the convolution operator
\[
 T_\varphi=(id\otimes\varphi)\Delta_X
\]
on $L^2(B,h)$. This is a contraction by invariance of $h$ and the Schwarz inequality. Put $L^2_0=L^2(B,h)\ominus\mathbb C1$.

\begin{prop}\label{gaptest}
Suppose there is a finite list of nontrivial irreducibles and a constant $c>0$ with the following property. For every nontrivial irreducible $v$ and every unit $\eta\in K_v$ we can write $v\subset a\otimes b$, with $a$ irreducible of dimension at most $q$, so that
\[
 \|R-1_H/\dim H\|_{HS}\geq c
\]
and all nontrivial constituents of $a\otimes\bar a$ belong to the list. Then testing the list suffices for relative inner faithfulness. For any model passing the test and any faithful tracial state $\tau$ on its image, there are $C<\infty$ and $\rho<1$ such that
\[
 \|T_{\tau\pi}^m|_{L^2_0}\|\leq C\rho^m
\]
for every $m\geq1$.
\end{prop}

\begin{proof}
We may assume the space is nonconstant. Over the list, ignoring empty column spaces, take the minimum $\delta$ of $\|\pi(w\zeta)-\zeta\otimes1\|_{2,\tau}$ on the unit spheres of $K_w$, summing the squares over entries. It is strictly positive by compactness. Decompose the matrix in Lemma \ref{prefix} as above. Summing squares on the nontrivial components gives
\[
 \delta c\leq\|\pi(aRa^*)-R\otimes1\|_{HS,\tau}
 \leq (1+\sqrt q)\|Y-\lambda\eta\otimes1\|_{HS,\tau}.
\]
In particular a fixed unit column is impossible. A faithful trace exists on the image of a matrix model. Indeed evaluations at a countable set of points suffice to norm this separable algebra, and we can average their normalized traces with strictly positive weights.

On the copy of the column space belonging to a fixed row of $v$, the operator $T_{\tau\pi}$ acts by $P_vM_v|_{K_v}$. Schur orthogonality makes this identification isometric up to a constant. Minimizing the squared last norm over phases gives $2-2|\langle M_v\eta,\eta\rangle|$. Thus the numerical radius on $L^2_0$ is at most
\[
 r_0=1-\frac{\delta^2c^2}{2(1+\sqrt q)^2}<1 .
\]
On a circle of radius $\rho$ between $r_0$ and 1, the resolvent has norm at most $1/(\rho-r_0)$, by the scalar product bound applied to the operator and its adjoint. The Cauchy integral formula gives $C=\rho/(\rho-r_0)$.
\end{proof}

This is an estimate on the whole orthogonal complement of the constants. Pointwise convergence of convolution powers on individual coefficients would only require a spectral radius bound separately on each finite dimensional space.

\section{Free rectangular orbits}

Take a rectangular matrix, act on it by rotations on both sides, and keep track of the initial and final spaces. We will see that, for the free rotations, these 2 spaces suffice for testing relative inner faithfulness whenever at least one of them is proper. At half rank one has to allow for an exchange of a space with its orthogonal complement.

Consider $G_M\times G_N$, with $G_d=O_d^+$ throughout or $G_d=U_d^+$ throughout, and let $a,b$ be the fundamental representations. For $1\le r\le\min(M,N)$ take the rectangular matrix $J$ with ones at the first $r$ diagonal positions and zeros elsewhere. We use the embedded orbit of \cite{p078,p081}, whose coordinates are
\[
 T=aJb^*,\qquad T_{ij}=\sum_{s=1}^r a_{is}\otimes b_{js}^* .
\]
Thus the polynomial algebra is generated by the entries of $T$, with the action inherited from the coproduct. We write ${\widehat T}=\pi(T)$ for a model, $P={\widehat T}{\widehat T}^*$ and $Q={\widehat T}^*{\widehat T}$. Before applying the model these last 2 matrices are $aR_Ma^*$ and $bR_Nb^*$, where $R_d$ projects onto $W=span(e_1,\ldots,e_r)\subset\mathbb C^d$. In the unitary case we have a second pair of projections obtained by replacing ${\widehat T}$ by its entrywise adjoint $\overline{\widehat T}$, since the entries from the 2 groups commute.

Recall from \cite{unit} that in dimension $d\ge2$ an irreducible is indexed by a word $w$, in a single self-conjugate letter for $O_d^+$ and in the letters $+,-$ for $U_d^+$. The latter denote the fundamental representation and its conjugate. On the tensor space of $w$ the irreducible acts on the range of the projection $p_w$ onto the common kernel of the adjacent contractions of conjugate letters. We call a run alternating when each pair of successive letters consists of conjugates. Thus $p_w$ factors over the maximal alternating runs. On a run of length $j$ write $H_j$ for the range and $p_j$ for the projection. These are the usual spaces and projections for $O_d^+$. The empty word gives the trivial representation.

Call a side of dimension $d$ proper when $r<d$. We can put either side first when examining a column, by interchanging the tensor factors. Here is the observation which allows us to use the frame calculation of \cite{p075}.

\begin{lem}\label{rectcolumns}
On a proper side, every column vector of the orbit with word $w$ on this side belongs to
\[
 p_w(W^{\otimes |w|})\otimes E ,
\]
where $E$ is the representation space on the other side. If exactly one side is proper, every nontrivial column has a nonempty word on this side.
\end{lem}
\begin{proof}
The orbit lies in the product of the 2 algebras generated by the first $r$ columns. On the chosen side the inputs of a monomial are in tensor powers of $W$. Apply the noncrossing pair maps to the word $w$, followed by $p_w$. Any output cup is killed, and the remaining maps contract input pairs and retain vectors in $W$ on the through strings. This gives the asserted inclusion.

Suppose now that the other side is full. Haar averaging on the proper side pairs off all inputs by noncrossing pairings, respecting the colors in the unitary case. Each such pair identifies 2 summation indices in the monomial on the full side. Starting with an adjacent pair we can sum over a complete row of the matrix and its conjugate, obtaining a Kronecker symbol. Continuing in this way leaves a scalar. Thus the trivial representation on the proper side occurs only with the trivial representation on the full side.
\end{proof}

We give a quantitative version of the slice argument. All density matrices here have ordinary trace one, and $\|A\|_1=Tr(|A|)$. We allow an arbitrary auxiliary Hilbert space, since a column of a product action need not be a simple tensor.

\begin{lem}\label{slices}
Let $r<d$, let $w$ be nonempty and let $\xi$ be a unit vector in $p_w(W^{\otimes |w|})\otimes E$. Take $l=1$ if the first maximal alternating run has length one and $l=2$ otherwise. The density $\rho$ of $\xi$ on the first $l$ legs satisfies
\[
 \left\|\rho-\frac{p_l}{\dim H_l}\right\|_1\ge\frac1{6d}.
\]
The bound is independent of the word and of $E$.
\end{lem}
\begin{proof}
For $l=1$ the first leg lies in $W$. Testing on $e=e_d$ gives a discrepancy of $1/d$. Otherwise, absorb all legs after the first alternating run into $E$, and denote the length of this run by $n\ge2$. Put $A$ and $B$ equal to the probabilities of observing $e$ on the first leg and $e,e$ on the first 2 legs, respectively. For the normalized projection onto $H_2$, given by
\[
 \frac{p_2}{d^2-1}=\frac{1}{d^2-1}\left(1-\frac{\Omega\Omega^*}{d}\right),
 \qquad \Omega=\sum_{i=1}^d e_i\otimes e_i ,
\]
the corresponding probabilities are $A_0=1/d$ and $B_0=1/[d(d+1)]$.

Suppose $d\ge3$. Write $D_j=\dim H_j$, so that $D_0=1$, $D_1=d$ and $D_j=dD_{j-1}-D_{j-2}$. The recursion of Wenzl \cite{jw} for the Jones-Wenzl projection on $\mathbb C^d\otimes H_{j-1}$ reads
\[
 p_j=1-c_j C_jC_j^*,\qquad
 C_j=(1\otimes p_{j-1})(\Omega\otimes 1_{H_{j-2}}),\qquad
 c_j=\frac{D_{j-2}}{D_{j-1}}\le\frac1{d-1}.
\]
Here and below we omit the identity on the auxiliary space. Let $T_jv=p_j(e\otimes v)$ and $S_j=T_j^*$, so $S_j$ slices the first leg by $e$. Slicing $C_j$ gives $T_{j-1}$. Thus for $j\ge2$ we have
\[
 T_j^*T_j=1-c_jT_{j-1}T_{j-1}^*\ge\frac12\,1 .
\]
The same bound holds for $T_1$, an isometry. Write $\xi=p_n\chi$ with $\chi\in W\otimes H_{n-1}\otimes E$, by projecting the last $n-1$ legs of an input first. The first slice of $\chi$ vanishes. Hence
\[
 S_n\xi=-c_nT_{n-1}C_n^*\chi,\qquad
 B=\|S_{n-1}S_n\xi\|^2\ge\frac12\|S_n\xi\|^2=\frac A2 .
\]
Indeed $S_{n-1}$ has squared singular values at least $1/2$ on the range of $T_{n-1}$. Since $A_0/2-B_0\ge1/(4d)$, at least one of $|A-A_0|,|B-B_0|$ is at least $1/(6d)$.

At $d=2$ we have $r=1$. Apply $e_1\to e_2$, $e_2\to-e_1$ on the even legs of the run. Each cup becomes antisymmetric up to sign, so $H_n$ becomes the symmetric tensor space. The projection of $e_1^{\otimes n}$ becomes a multiple of the symmetrization of a word having $a=\lceil n/2\rceil$ entries $e_1$ and $b=\lfloor n/2\rfloor$ entries $e_2$. The first run therefore contributes a single line, even with $E$ present. Observing $e_2,e_2$ before this change amounts to observing $e_2,e_1$ afterwards. Thus $B=ab/[n(n-1)]>1/4$, while $B_0=1/6$. In all cases a projection detects the stated discrepancy, proving the bound.
\end{proof}

We measure degrees separately in the 2 variables, by the lengths of the irreducible words. The total length is their sum, which need not be the degree in the entries of $T$. A pure column on one side means that the representation on the other side is trivial.

\begin{thm}\label{rectdegree}
For $r<\max(M,N)$ relative inner faithfulness is equivalent to the absence of nonzero fixed pure columns of alternating lengths $2,4$ on the proper sides. In the unitary case we take both initial colors.
\end{thm}
\begin{proof}
Suppose the tests pass and take a nontrivial fixed unit column. By Lemma~\ref{rectcolumns} we can choose a proper side with a nonempty word. Use Lemma~\ref{prefix} with the first $l$ legs of Lemma~\ref{slices}, contracting all the remaining legs, including those on the other side. The resulting density gives a fixed pure column for the representation on $H_l$ tensored with its conjugate. For $l=1$ this tensor product has the trivial summand and the alternating summand of length $2$. For $l=2$ we have in addition the alternating summand of length $4$, by the fusion rules. Thus the density must be scalar on $H_l$, contradicting Lemma~\ref{slices}. The converse is immediate.
\end{proof}

\medskip
\noindent\textbf{The obstruction at half rank.}

We now turn the preceding tests into equations on projections. On a proper side of size $d$ let $Z$ be $P$ on the left and $Q$ on the right. For an alternating word beginning with $-$ use instead the same expression formed from $\overline{\widehat T}$. We write $R=R_d$, $V=W^\perp$, $s=d-r$ and
\[
 \Omega_W=\sum_{i\le r}e_i\otimes e_i,\qquad
 v=p_2\Omega_W=\Omega_W-\frac rd\Omega .
\]
Under the identification of $e_i\otimes e_j$ with the matrix unit $e_{ij}$, the vector $v$ is the centered projection $R-(r/d)1_d$. Its column under the model is $Z-(r/d)1_d\otimes1$.

\begin{lem}\label{purecups}
The pure column space of alternating length $2$ is $\mathbb C v$. At alternating length $4$ it is spanned by the projections under $p_4$ of
\[
 \Omega_W\otimes\Omega_W,\qquad
 \sum_{i,j\le r} e_i\otimes e_j\otimes e_j\otimes e_i .
\]
These descriptions hold for each choice of the initial color.
\end{lem}
\begin{proof}
As in the calculation of pure columns in \cite{p081}, average the other side of a monomial. The input pairings coming from the Haar projection are noncrossing and identify the indices in the sums from $1$ to $r$. To extract an irreducible on the chosen side, apply a noncrossing pair map followed by the irreducible projection. Output cups are killed. Joining the remaining strings to the input pairing gives a noncrossing pairing of the outputs, with a factor $r$ for each closed loop. This gives the indicated spans. Conversely, contract the output indices on the other side with either of the allowed pairings. Invariance of the pairing gives exactly the corresponding restricted cups on the chosen side, which we can then project. This argument also applies when the other side has size one, since only the existence of the pairing maps and their spanning property are needed.
\end{proof}

In particular the test in length $2$ fails precisely when $Z=R\otimes1$. To examine length $4$ we use an algebra of matrices as in \cite{p075}. The small number of pure columns will allow us to describe its projections.

\begin{prop}\label{exchange}
Assume $Z\ne R\otimes1$. A nonzero fixed pure column of alternating length $4$ with the chosen initial color exists precisely when $d=2r$ and
\[
 Z=R\otimes F+(1_d-R)\otimes(1-F)
\]
for a projection $F\in D$. In particular an exchange of the $2$ complementary spaces is allowed on a summand of the model.
\end{prop}
\begin{proof}
Let $U$ denote the alternating irreducible of length $2$ with the chosen initial color, on $H_2$. Consider the matrices $A\in End(H_2)$ such that $UAU^*$ has entries in the orbit algebra and $\pi(UAU^*)=A\otimes1$. They form a $*$-algebra $\mathcal F$. We extend its elements by zero on $\mathbb C\Omega$. By the fusion rule for $U\otimes\bar U$ and the length $2$ test, the required fixed column exists precisely when $\mathcal F\ne\mathbb C p_2$.

In the identification with 4 tensor legs the entry $A_{ij,kl}$ has indices $i,j,l,k$, since taking adjoints reverses products. We claim that
\[
 \mathcal F\subset span\{p_2,\ vv^*,\ p_2(R\otimes R)p_2,\ p_2(R\otimes1_d)p_2\}.
\]
Indeed, apart from the scalar part we need only the 2 tensors of Lemma~\ref{purecups} projected by $p_4$. Before this projection the tensors give $\Omega_W\Omega_W^*$ and $R\otimes R$. In the noncrossing pairing expansion of $p_4$ every term other than the identity has an adjacent output cup. The outer cups disappear on compression by $p_2$ on the left and right. A middle cup gives $\delta_{jl}$ times a matrix on $i,k$ in the span of $1_d,R$, since the remaining string is either an unrestricted cup or a pair with common index in $W$. This proves the claim.

Write $H_2(W)=W^{\otimes2}\ominus\mathbb C\Omega_W$ and define $H_2(V)$ in the same way. On the orthogonal summands
\[
 \mathbb C v,\qquad H_2(W),\qquad W\otimes V,\qquad
 V\otimes W,\qquad H_2(V)
\]
of $H_2$ every matrix in the displayed span acts by scalars, with equal scalars on $V\otimes W$ and $H_2(V)$. Indeed on the span of $\Omega_W,\Omega-\Omega_W$ the compression leaves just the line of $v$. If $\mathcal F$ is nonscalar, spectral calculus therefore gives a nonzero projection $B\in\mathcal F$ killing the last 2 summands.

Put $k=Tr(B)$. Contracting the second index in $UBU^*$ gives the column of $Tr_2(B)$ for the first letter tensored with its conjugate. In coordinates, the 2 middle factors cancel by unitarity when we sum over their common output index. Thus the length $2$ test gives $Tr_2(B)=(k/d)1_d$. The first leg must have positive mass in $V$, so $B$ contains the line of $v$. This line alone contributes to that mass. Since $\|v\|^2=rs/d$, we obtain
\[
 \frac{sk}{d}=Tr(((1_d-R)\otimes1_d)B)
 =\frac{\|((1_d-R)\otimes1_d)v\|^2}{\|v\|^2}=\frac rd .
\]
In particular $k=r/s\le r$. Including $W\otimes V$ would give $k\ge1+rs$, and including a nonzero $H_2(W)$ would give $k\ge r^2$ with $r\ge2$. Both are impossible. We conclude that $B$ projects onto $\mathbb C v$, so $k=1$ and $r=s$.

Finally let $y=\pi(Uv)$, viewed as a column with entries in $D$. The condition for the line projection to belong to $\mathcal F$ is $yy^*=vv^*\otimes1$, since $Uv$ already has entries in the orbit algebra. Multiplying by the complementary projection shows that $y=v\otimes g$ with $gg^*=1$. Under the matrix identification this says
\[
 Z-\frac12 1_d\otimes1=\left(R-\frac12 1_d\right)\otimes g .
\]
Thus $g=g^*$, and $F=(1+g)/2$ is a projection. Conversely the stated formula gives this identity with $g=2F-1$, hence a nonscalar element of $\mathcal F$.
\end{proof}

Combining the 2 lengths gives the rectangular criterion.

\begin{thm}\label{recttest}
Let $1\le r<\max(M,N)$ with $r\le\min(M,N)$. A model of the free rectangular orbit is relatively inner faithful precisely when, on every proper side and for every indicated choice of $Z$, we have
\[
 \begin{array}{ll}
 Z\ne R_d\otimes1 & (d\ne 2r),\\[2pt]
 Z\ne R_d\otimes F+(1_d-R_d)\otimes(1-F) & (d=2r)
 \end{array}
\]
for all projections $F\in D$. The choices are ${\widehat T}{\widehat T}^*$ on the left and ${\widehat T}^*{\widehat T}$ on the right, with the corresponding expressions for $\overline{\widehat T}$ included in the unitary case.
\end{thm}
\begin{proof}
Apply Theorem~\ref{rectdegree}, Lemma~\ref{purecups} and Proposition~\ref{exchange}. At half rank the choice $F=1$ includes the failure in length $2$.
\end{proof}

For instance, take an ordinary point ${\widehat T}=AJB^*$ with $A,B$ permutation matrices. On a side of size $2r$ exchange the first and last $r$ indices. On any other proper side exchange just the indices $r,r+1$. Both tests of length $2$ on the proper sides pass, and the side of size $2r$ fails in length $4$. In fact no nontrivial column of total representation length less than $4$ is fixed. Odd total lengths are excluded by the simultaneous sign change on the 2 groups, and a fixed column of bidegree $(1,1)$ would have scalar density on the first leg of a proper side, impossible by Lemma~\ref{slices}. Thus the degree bound is sharp whenever a proper side has size $2r$.

\medskip
\noindent\textbf{The square case.}

At $M=N=r=d$ both projections are constant. We have the group itself, with the left and right action.

\begin{thm}\label{rectsquare}
For $d\ge2$ a model of the full square orbit fails to be relatively inner faithful precisely when ${\widehat T}=1_d\otimes Z$ for a unitary $Z\in D$, self-adjoint in the orthogonal case. Bidegree $(2,2)$ suffices, and total representation length $4$ is sharp.
\end{thm}
\begin{proof}
Write $u$ for the fundamental representation of $G_d$. The assignment $\theta(u_{ij})=u_{ji}^*$ defines an involutive $*$-automorphism reversing the coproduct, by the defining relations. The embedding taking $u$ to $T$ is $(id\otimes\theta)\Delta$, injective by applying the counit on the second side. For an irreducible $v$ put $v'_{ij}=\theta(v_{ji})$. This is an irreducible representation by the reversed coproduct and the simplicity of its coefficient coalgebra. It is unitary since the transpose of $v$ is unitary in the Kac case. The embedded coefficients are
\[
 (id\otimes\theta)\Delta(v_{ij})=\sum_k v_{ik}\otimes v'_{jk}.
\]
Thus each $v$ gives the single column with input $\sum_k e_k\otimes e_k$ for the exterior tensor product of $v,v'$. These columns exhaust the orbit by Peter-Weyl theory, and their first factors are inequivalent. A nontrivial column is fixed precisely when the representation of the function algebra defined by ${\widehat T}$ sends some nontrivial $v$ to the identity matrix.

If $v$ starts with the letter $c$, the fusion rule puts the irreducible of word $c\bar c$ inside $v\otimes\bar v$. Its image must be the identity too. Including the trivial summand, the whole tensor product of the first letter and its conjugate is therefore sent to the identity. With $Y={\widehat T}$ or $\overline{\widehat T}$ according to $c$, this gives
\[
 Y_{ij}Y_{kl}^*=\delta_{ij}\delta_{kl}1 .
\]
The off-diagonal entries vanish, and the diagonal entries are unitaries by unitarity of $Y$, hence all equal. Conversely a matrix of the stated form is the identity on the alternating tensor product of length $2$, giving a fixed column of bidegree $(2,2)$. The point ${\widehat T}=-1_d$ passes the fundamental tests. In the entries of $T$ the obstruction is quadratic. Since $v'$ has the same length as $v$ by the construction with $\theta$, this proves sharpness.
\end{proof}

This criterion uses both actions. For instance, a nonscalar permutation matrix passes it, whereas the powers of this point for left translations alone stay in a finite group.

At $d=1$ the orthogonal group has just one nontrivial character, so the test is ${\widehat T}\ne1$. For the unitary circle the model is relatively inner faithful precisely when ${\widehat T}^k\ne1$ for every positive integer $k$. Scalar roots of arbitrarily large order exclude a uniform degree bound in this last case.

\section{Singular values and convolution}

What changes if the nonzero singular values of our matrix are different? For instance suppose we act on a matrix with singular values $3,3,2,1,0,0$. We can now distinguish the plane of weight 3, the 2 lines of weights 2 and 1, and the kernel. We can also add these last 2 lines and obtain a decomposition into 3 planes. The model might permute these planes without fixing any one of them.

By singular value decomposition we can work in singular bases. Indeed conjugating the fundamental matrix by an ordinary orthogonal or unitary matrix preserves the respective free group and its coproduct. Left and right changes of coordinates therefore transport the pointed orbit and the model together.

Take a real diagonal rectangular matrix $C$ of rank $1\le r<\min(M,N)$ with positive diagonal entries in the first $r$ positions. Use the same free groups as before and put $T=aCb^*$, ${\widehat T}=\pi(T)$. On a side of size $d$ let $R_0,\ldots,R_t$ be the spectral projections of $CC^*$ or $C^*C$, with $R_0$ corresponding to zero. Write $W_i=R_i\mathbb C^d$, $m_i=\dim W_i$ and
\[
 \mathcal D=span(R_0,\ldots,R_t).
\]
On that side form $Z={\widehat T}{\widehat T}^*$ or ${\widehat T}^*{\widehat T}$ as appropriate, and in the complex case also make the test with $\overline{\widehat T}$. Let $\delta$ send each $R_i$ to the corresponding spectral projection of $Z$, allowing zero as the image of a projection. Indeed, by interpolation this is the model applied to $uR_i u^*$, where $u$ is the chosen fundamental matrix or its conjugate. In particular $\delta$ is a $*$-homomorphism preserving the ordinary matrix trace.

\begin{thm}\label{weights}
For $r<\min(M,N)$ the model is relatively inner faithful precisely when, for every side and color, the only $*$-subalgebra $\mathcal A\subset\mathcal D$ satisfying
\[
 \delta(\mathcal A)\subset\mathcal A\otimes D
\]
is the scalar algebra. Thus one need only consider partitions of the singular spaces into larger blocks, including the kernel among the spaces to be partitioned.
\end{thm}

\begin{proof}
A preserved algebra of dimension at least 2 gives a fixed projection onto its traceless part inside $H_2$. In fact the images of a trace-orthonormal basis of this part make up a square isometry by preservation of trace. It is unitary by evaluation at each parameter. Thus the sum of the outer products of the columns equals the original projection tensored with 1. This is a nonscalar projection since $t\leq d-1<d^2-1$. Decomposing $U\otimes\bar U$ as in Proposition \ref{exchange} gives a fixed nontrivial column.

For the converse, the inclusion in Lemma \ref{rectcolumns} still applies because the same frame algebras suffice. Both sides are proper, so a failure gives a fixed pure column of alternating length 2 or 4. In the pairing computation of Lemma \ref{purecups}, a path with $l$ middle positions now contributes the $l$-th power of the corresponding diagonal entry of $C$. Its label therefore still ranges over the positive indices, with weight constant on each $W_i$. In length 2 we get precisely the traceless part of $\mathcal D$, by the interpolation above. A fixed element there generates a nonscalar preserved algebra.

Suppose this test passes and length 4 fails. As before we get a nonscalar algebra $\mathcal F$ of fixed matrices on $H_2$. Put $\Omega_i=\sum_{e_j\in W_i}e_j\otimes e_j$ and let $L$ be the traceless part of $\mathcal D$, expressed in tensors. The span calculation for $\mathcal F$ now gives the following list of possible terms, with $i,j>0$,
\[
 p_2,\qquad (p_2\Omega_i)(p_2\Omega_j)^*,\qquad
 p_2(R_i\otimes R_j)p_2,\qquad p_2(R_i\otimes 1_d)p_2 .
\]
Indeed the disjoint and nested pairings carry a weight on each of their 2 paths. A middle cup in the projection leaves a single weighted path or an unrestricted cup. This proves the inclusion in the indicated span, which is all we need.

These operators preserve $L$ and act by scalars on each $W_i\otimes W_j$ for $i\ne j$ and on each $H_2(W_i)$. The scalar is the same on all summands starting with $W_0$ outside $L$. Choose a nonzero projection $B\in\mathcal F$ vanishing on these last summands. Put $k=Tr(B)$. The partial trace is $(k/d)1_d$ by the length 2 test. The component in $L$ can contribute at most the mass of the full projection onto $L$ on the first block. Consequently
\[
 \frac{m_0 k}{d}=Tr((R_0\otimes1_d)B)
 \leq 1-\frac{m_0}d<1 .
\]
Here the projection onto $L$ is the sum of the projections onto the lines of the $\Omega_i$, including $i=0$, minus the projection onto $\mathbb C\Omega$.

Thus $k/d<1$. A whole summand $W_i\otimes W_j$ would contribute $m_j$ on $W_i$ to the partial trace, and a nonzero $H_2(W_i)$ would contribute $m_i-1/m_i>1$. Hence the range of $B$ lies in $L$. Its vectors have columns given by $\delta$. Since the sum of their outer products for an orthonormal basis is taken to $B\otimes1$, these columns stay in the range of $B$ over $D$. The $*$-algebra generated by this range is therefore preserved.
\end{proof}

There is an arithmetic restriction on any partition needed beyond the first test. If the blocks have projections $F_j$ and sizes $k_j$, take the trace-orthonormal basis $F_j/\sqrt{k_j}$ of the preserved algebra. Unitarity of its coefficient matrix shows that the sum of the products of these basis elements with their adjoints is fixed. This is
\[
 \sum_j\frac1{k_j}F_j .
\]
If length 2 passes this matrix is scalar, so the blocks have equal size. The example of 3 planes can indeed occur. In dimension 6 rotate the 3 planes cyclically on one side and take a generic rotation on the other. The first rotation fixes no nonconstant block function. It moves one unsplit plane onto the other and the second onto the sum of the lines. The second rotation fixes no nonzero proper coordinate sum. For the latter assertion about fixed projections it suffices to avoid a finite union of proper closed subgroups.

\medskip
\noindent\textbf{Convolution on free orbits.}

There is a difference between the estimate in \cite{p082} for commutators and the one we want here. We have a walk specified by the model, and the rate of convergence to equilibrium should depend on this model. For comparison, Freslon \cite{freslon} studies cut-off for specific walks on $O_N^+$ as $N$ grows. Here the dimensions are fixed and we seek one estimate for all the nonconstant representations. A point close to the base point can make even the first few coefficients converge slowly.

\begin{thm}\label{rectgap}
For the free rectangular orbit of rank $r<\max(M,N)$ with all positive singular values equal, and also for arbitrary positive singular values when $r<\min(M,N)$, let $\pi$ be relatively inner faithful. For every faithful tracial state $\tau$ on $\pi(B)$ there are $C_0<\infty$ and $0<\rho<1$ such that
\[
 \|T_{\tau\pi}^m f-h(f)1\|_2\le C_0\rho^m\|f-h(f)1\|_2
\]
for all $f\in L^2(B,h)$ and all $m\ge1$.
\end{thm}
\begin{proof}
Scaling the matrix by a nonzero constant leaves the algebra unchanged. In each case every nonconstant column has a nonempty word on some proper side. Put $D_0=\max(M,N)$. Lemma \ref{slices} gives a trace norm discrepancy of at least $1/(6D_0)$ in dimension at most $D_0^2$. Thus we can take $q=D_0^2$ and $c=1/(6D_0^2)$ in Proposition \ref{gaptest}, with the pure alternating representations of lengths 2 and 4 as our list.
\end{proof}

This proof also works for the first $r<d$ columns of a single free orthogonal or unitary matrix, with the one-sided action. More generally it works for any nonconstant invariant subalgebra of such a frame algebra. Indeed all column spaces can only decrease. For the orbit of the projection $R_d$ under $O_d^+$ we get the following particularly simple walk.

\begin{cor}
On the free Grassmannian of rank $r$ in dimension $d>r$ an ordinary point $P$ gives exponential convergence to the integral in $L^2$ exactly when $P\ne R_d$ and $P\ne1_d-R_d$. The second exclusion matters only for $d=2r$.
\end{cor}
\begin{proof}
The orbit of the projection has the single input $p_2\Omega_W$ in length 2, and its length 4 space is contained in the span of Lemma \ref{purecups}, by noncrossing contractions of copies of $\Omega_W$. Thus the necessity argument for a fixed column in Proposition \ref{exchange} applies unchanged. Conversely $R_d$ fixes the centered column, and $1_d-R_d$ fixes its line projection at half rank. In either case there is a nonconstant fixed function for the walk.
\end{proof}

For example, rotate one coordinate of $W$ into a plane with one coordinate of $W^\perp$, through an angle strictly between 0 and $\pi/2$. This works at every rank. If $d\ge3$ the factor theorem of \cite{p082} excludes any stationary model of finite size on this Grassmannian. Indeed the GNS algebra of a stationary model of size $K$ embeds, after removal of a trace kernel, in a matrix algebra of size $K$ over an abelian von Neumann algebra. Such an algebra satisfies a matrix polynomial identity.

\begin{cor}\label{rectbalance}
For every orbit in Theorem \ref{rectgap}, balance on the entries of $T$ gives $\mathcal E=\mathcal I=\{2,3,\ldots\}$. In fact we can use a single point with commuting entries at every such size. If $\max(M,N)\geq3$ there is no stationary model of finite size.
\end{cor}
\begin{proof}
The Haar values of the entries are zero by a sign change, and size 1 is excluded by the positive constant $\sum_{ij}T_{ij}T_{ij}^*$. Choose an ordinary point $ACB^*$ passing the test. Indeed on each proper side we can choose a real rotation taking no nonempty proper sum of the spectral spaces to any such sum. Each forbidden condition cuts out a proper closed subset with empty interior in the rotation group. This works also for the conjugate tests.

On a proper side take an even dimensional real subspace containing the corresponding support at our point, of dimension $r$ or $r+1$. Split it into planes. For $j=0,\ldots,K-1$ rotate simultaneously in the planes by $2\pi j/K$, acting as the identity outside. The resulting matrices sum to zero, since the rotations sum to zero on the support. Their direct sum as evaluations contains the original point and is therefore relatively inner faithful.

For the last assertion evaluate the other group at the identity. Up to nonzero scalar multiples the image contains a full column on the larger side, or its adjoints. In the complex case we can further pass to the orthogonal group. The resulting free real sphere violates every standard identity as seen above.
\end{proof}

\section{Free Grassmannians and entanglement}\label{grassent}

How many lines do we need to see all directions equally well? In $\mathbb C^N$ we need at least $N$ lines if the average of their projections is to be $1_N/N$. An orthonormal basis does the job. On the free space of lines we will need matrices of size only $\lceil\sqrt N\rceil$.

Let $1\leq r<N$ and put $R=diag(1_r,0_{N-r})$. We use the free Grassmannian of \cite{p081}, with coordinates $p=uRu^t$ for the fundamental matrix of $O_N^+$. In particular $p_{ij}^*=p_{ji}$. We first explain why we can construct matrix points directly, without having to complete any frames.

\begin{prop}\label{grasspresentation}
The full orbit algebra is universal for a matrix $p\in M_N(B)$ subject to
\[
 p=p^*=p^2,\qquad \sum_i p_{ii}=r1 .
\]
In particular its scalar points are all the complex orthogonal projections of rank $r$.
\end{prop}
\begin{proof}
The universal algebra exists since the entries of a projection have norm at most 1. The substitution $p\to upu^t$, with the 2 sets of entries on separate tensor legs, preserves the relations and defines an action. In averaging a word in the $p_{ij}$, the input indices are contracted according to noncrossing pairings. A pair of neighbors in the same factor gives $\sum_i p_{ii}=r1$. A pair of neighbors in successive factors gives $\sum_j p_{ij}p_{jk}=p_{ik}$. In either case we can remove the pair and continue. Thus the average is scalar, and the action is ergodic. By the full norm result of \cite{p075} the orbit map at the character $p=R$ is an isomorphism onto its image.
\end{proof}

The classical subgroup $O_N$ moves $R$ only through real projections. The full set of scalar points is larger. The same presentation holds for the orbit $uRu^*$ under $U_N^+$, since every noncrossing pairing of an alternating word pairs opposite colors.

We balance on the span of $1$ and the $p_{ij}$. By orthogonality $h(p_{ij})=(r/N)\delta_{ij}$. Writing $Tr_N,Tr_K$ for the ordinary partial traces over the indicated factors, we obtain the compact parameter space
\[
 Y_{N,r,K}=\left\{P=P^*=P^2\in M_N\otimes M_K\ \bigg|\
 Tr_N P=r1_K,\quad Tr_K P=\frac{rK}N1_N\right\}.
\]
The universal model sends $p_{ij}$ to the function $P\to P_{ij}$. When is the space nonempty? When do its points recover the integral by convolution?

\begin{thm}\label{grassbalance}
The free Grassmannian admits a balanced point of size $K$ exactly when
\[
 r(N-r)K^2+\gcd(N,rK)^2\geq N^2 .
\]
In this case we can choose such a point relatively inner faithful for the $O_N^+$ action.
\end{thm}
\begin{proof}
The rank of $P$ is $rK$. Choose an orthonormal basis $v_1,\ldots,v_{rK}$ of its range and consider the unit vector
\[
 \psi=\frac1{\sqrt{rK}}\sum_{a=1}^{rK}v_a\otimes e_a
 \ \in\ \mathbb C^N\otimes\mathbb C^K\otimes\mathbb C^{rK}.
\]
The densities on the 3 individual factors, obtained by tracing out the other 2 factors in $\psi\psi^*$, are
\[
 \frac{Tr_K P}{rK},\qquad \frac{Tr_N P}{rK},\qquad \frac{1_{rK}}{rK}.
\]
Thus all 3 densities are scalar. Such a vector is called locally maximally entangled. Conversely, for any such vector the third density gives orthonormality of the $v_a$ in this expansion, and the other 2 densities give exactly our partial trace equations.

By the theorem of Bryan, Reichstein and Van Raamsdonk \cite{brv}, existence in dimensions $a,b,c$ is equivalent to
\[
 abc-a^2-b^2-c^2+\gcd(a,b)^2+\gcd(b,c)^2+\gcd(c,a)^2-\gcd(a,b,c)^2\geq0 .
\]
For $a=N,b=K,c=rK$ the term $\gcd(b,c)^2$ cancels $b^2$, and the first and last gcd terms cancel each other. This gives the stated criterion.

For inner faithfulness we use the argument of Proposition \ref{exchange}. The column spaces in lengths 2 and 4 for $p$ are contained in those of Lemma \ref{purecups}, and the reduction to these lengths applies by Lemma \ref{slices}. Balance excludes $P=R\otimes1_K$. Thus the only possible obstruction is $N=2r$ and
\[
 P=R\otimes F+(1_N-R)\otimes(1_K-F)
\]
for a projection $F$ of rank $K/2$. In that case rotate the first factor in the plane of $e_1,e_{r+1}$ through $\pi/4$. The new point is balanced and has an off-diagonal block equal up to sign to $(2F-1_K)/2$, hence passes the test. The universal model then passes by evaluation.
\end{proof}

The appearance of a gcd might suggest that the set of permitted sizes has gaps. In fact there is just one integer to check.

\begin{cor}\label{grassminimum}
Put $s=\min(r,N-r)$ and $k=\lceil\sqrt{N/s}\rceil$. The permitted sizes are all integers starting at $k$ or $k+1$, according as $k$ passes or fails the inequality of Theorem \ref{grassbalance}.
\end{cor}
\begin{proof}
We can replace $P$ by its complement, so assume $r=s$. A rank one projection has partial trace over $\mathbb C^K$ of rank at most $K$. Thus $N\leq rK^2$. Conversely $K\geq N/\sqrt{r(N-r)}$ suffices by the theorem. With $t=\sqrt{N/r}\geq\sqrt2$ the difference between the 2 real bounds is
\[
 \frac{t^2}{\sqrt{t^2-1}}-t
 =\frac{t}{\sqrt{t^2-1}(t+\sqrt{t^2-1})}<1 ,
\]
as claimed.
\end{proof}

Size 2 works at half rank and otherwise precisely when $|N-2r|$ divides $N$. Indeed the test reads $\gcd(N,2r)\geq |N-2r|$. Thus the least sizes for planes in dimensions 6 and 7 are 2 and 3 respectively. In both dimensions the elementary rank bound gives $K\geq2$. For $N=7$ and $r=K=2$ the criterion becomes $40+1\geq49$, which fails. Thus even when the range of the projection has enough dimensions to cover the first factor after taking a partial trace, there can still be an obstruction to having both marginals scalar.

\begin{prop}\label{grassweyl}
When $s=\min(r,N-r)$ divides $N$, the least balanced size is $\lceil\sqrt{N/s}\rceil$. With commuting entries the least size is $N/s$. Both minima can be attained by relatively inner faithful points.
\end{prop}
\begin{proof}
By complementation assume $r=s$ and put $m=N/r$. For $K^2\geq m$ take $m$ unitaries $U_i\in M_K$ orthonormal for the normalized trace inner product. For instance take distinct products $A^aB^b$ with $0\leq a,b<K$, where $Ae_j=e_{j+1}$ and $Be_j=e^{2\pi i j/K}e_j$ on indices modulo $K$. The matrix
\[
 P^{(1)}_{ij}=\frac1m U_iU_j^*,\qquad 1\leq i,j\leq m ,
\]
is a projection with $Tr_m P^{(1)}=1_K$ and $Tr_K P^{(1)}=(K/m)1_m$. Use $r$ copies down the diagonal on the first factor.

Commuting entries give, after simultaneous diagonalization, $K$ ordinary projections of rank $r$ with scalar average. Their ranges must span $\mathbb C^N$, so $K\geq m$. An orthogonal decomposition into $m$ spaces of dimension $r$ attains the bound. The rotation in the proof of Theorem \ref{grassbalance} preserves commutativity when needed.
\end{proof}

There is also information about the geometry of the parameter space. Conjugation by $U_K$ is unitary equivalence of the representations. We can further allow changes of basis by $U_N$ in the first factor, since these preserve both partial trace conditions. This larger equivalence concerns the matrices themselves. Even conjugation by $O_N$ can change whether an individual model is relatively inner faithful at the chosen base point.

\begin{prop}\label{grassgeometry}
Whenever $Y_{N,r,K}$ is nonempty it is connected. Its quotient by $U_N\times U_K$ is homeomorphic to a complex projective variety. With
\[
 \Delta=r(N-r)K^2-N^2-K^2+2,\qquad b=\max(K,\gcd(N,rK)),
\]
the variety has dimension $\Delta$ if $\Delta>-2$, dimension $\max(b-3,0)$ if $\Delta=-2$, and is a point if $\Delta<-2$.
\end{prop}
\begin{proof}
The map $\psi\to P$ above identifies the fibers with the choices of orthonormal basis of the range, hence with the orbits of $U_{rK}$. It is continuous since $P=rK\,Tr_{rK}(\psi\psi^*)$. By compactness the quotient in the assertion is therefore the space of locally maximally entangled states modulo all 3 local unitaries. By Kempf-Ness as in \cite{brv}, this is the projective invariant theory quotient for the product of the 3 special linear groups. In their dimension formula the largest of the pairwise gcds of $N,K,rK$ is $\max(K,\gcd(N,rK))$, since $\gcd(N,K)$ divides $K$. This gives the stated values. The invariant ring is a domain, so this projective variety is irreducible and connected. The quotient map from $Y_{N,r,K}$ is closed with connected fibers, giving the result.
\end{proof}

In particular the models of size 2 at half rank already give a variety of dimension $N-3$ for even $N\geq4$. At the other extreme, for lines with $N=K^2$ we have a single equivalence class, represented by the full list of Weyl unitaries. 

\begin{cor}
The least stationary balanced size is $2$ for $N=2$ and infinite for $N\geq3$.
\end{cor}
\begin{proof}
For $N=2$ write $p_{11}=a,p_{12}=b,p_{22}=1-a$. The projection equations give $ab=ba$ and $bb^*=b^*b=a-a^2$, hence the algebra is commutative. The complement map $p\to1-p$ commutes with the action and preserves the invariant measure by uniqueness. Pairing complementary projections thus gives a stationary balanced model of size 2.

For $N\geq3$ we can assume $N-r\geq2$ by complementation. Put $m=N-r+1$ and use the rank one formula of Proposition \ref{grassweyl} with $U_1=1$, $U_2,U_3$ the free generators of the full group algebra of $\mathbb F_2$, and the remaining unitaries equal to 1. Adjoin a constant identity block of size $r-1$. By Proposition \ref{grasspresentation} this gives a quotient onto the free group algebra at the polynomial level. Its free semigroup excludes a standard identity, hence also stationarity. Compare the factor results of \cite{p082}.
\end{proof}

\medskip
\noindent\textbf{Lifting the lines.}
We can now compare the universal models of the free lines with those of the free sphere. For $r=1$ the projection is $p_{ij}=x_ix_j$, so a sphere point balanced up to order 2 gives a balanced point of the line space. The converse fails even when both parameter spaces are nonempty. We have the following sharp bound for the cost of lifting one point.

\begin{thm}\label{lifting}
Let $2\leq N\leq K^2$. Every balanced point of size $K$ on the space of free lines occurs as a summand of the restriction of a free real sphere point of size $2K$ balanced up to order $3$. For each such $N,K$ there are points requiring size at least $2K$, even with no balance imposed on the lifting.
\end{thm}
\begin{proof}
Write $P=VV^*$ with $V:\mathbb C^K\to\mathbb C^N\otimes\mathbb C^K$ an isometry, and let $V_i$ be its $K\times K$ blocks. Our 2 marginals and the isometry condition give
\[
 \sum_i V_i V_i^*=\sum_i V_i^* V_i=1_K,\qquad
 tr(V_i V_j^*)=\frac{\delta_{ij}}N .
\]
Thus we can take the sphere point
\[
 A_i=\begin{pmatrix}0&V_i\\ V_i^*&0\end{pmatrix},\qquad
 A_iA_j=\begin{pmatrix}P_{ij}&0\\ 0&V_i^*V_j\end{pmatrix}.
\]
The covariances are correct and every odd product has trace zero. The first summand gives the prescribed point.

For sharpness take the Weyl construction with $V_1=1_K/\sqrt N$ and $V_2=\lambda Z/\sqrt N$, where $Ze_a=w^ae_a$, $w=e^{2\pi i/K}$, $|\lambda|=1$ and $\lambda^{2K}\ne1$. Fill the remaining positions with distinct remaining Weyl matrices divided by $\sqrt N$.

Suppose $A_i$ are sphere matrices of size $L$ giving our point on a summand, with inclusion $J:\mathbb C^K\to\mathbb C^L$. Stack the $J^*A_i$ vertically to form $B$. We have
\[
 (BB^*)_{ij}=J^*A_iA_jJ=P_{ij},\qquad B=VD,\qquad DD^*=1_K ,
\]
where $D=V^*B$. Put $H=DJ$. All the matrices $V_iH=J^*A_iJ$ are Hermitian. The first gives $H=H^*$ and the second gives $\lambda ZH=\bar\lambda HZ^*$. Hence
\[
 (\lambda^2 w^{a+b}-1)H_{ab}=0 .
\]
Our choice of phase forces $H=0$. Thus the isometries $J$ and $D^*$ have orthogonal ranges in $\mathbb C^L$, proving the lower bound.
\end{proof}

For the universal models we keep the choice of frame as a parameter. Indeed the compact space of isometries $V$ satisfying the displayed equations maps onto $Y_{N,1,K}$ by $V\to VV^*$. Pulling back the universal model along this surjection preserves its kernel. It then occurs in the first corner of the restricted model of size $2K$, with no continuous choice of bases over $Y_{N,1,K}$ required.

\medskip
\noindent\textbf{The parameter space in size 2.}
We finish with a description before taking the quotient by changes of basis. The construction of locally maximally entangled states with one qubit in Bryan, Leutheusser, Reichstein and Van Raamsdonk \cite{blrv} suggests looking at the 2 diagonal blocks of the projection. In our setting we can keep the basis of the qubit fixed throughout.

\begin{thm}\label{qubit}
Put $\delta=|N-2r|$. If $\delta>0$ the space $Y_{N,r,2}$ is empty unless $\delta\mid N$, in which case we have
\[
 Y_{N,r,2}\simeq U_N/(1_{N/\delta}\otimes U_\delta)
\]
as a homogeneous space for the first factor alone. At half rank every point is conjugate under $U_N$ to $diag(Q_1,\ldots,Q_N)$ for rank one projections $Q_i\in M_2$ with $\sum_i Q_i=(N/2)1_2$, and every such list works.
\end{thm}
\begin{proof}
Replace $P$ by $1-P$ if necessary and assume $2r\leq N$. Write $\alpha=2r/N$ and $\beta=1-\alpha$. In blocks indexed by the second factor we have
\[
 P=\begin{pmatrix}A&B\\B^*&\alpha1_N-A\end{pmatrix},\qquad
 0\leq A\leq\alpha1_N,\qquad Tr(A)=r,\quad Tr(B)=0 .
\]
The remaining projection equations are
\[
 [A,B]=\beta B,\qquad BB^*=A(1-A),\qquad
 B^*B=(\alpha-A)(\beta+A).
\]
For $\beta>0$ the matrix $B$ raises an eigenvalue of $A$ by $\beta$, and $B^*$ lowers it by the same amount. Raising cannot stop before $\alpha$, nor lowering before 0, by the last 2 formulas. Thus $\alpha=t\beta$ for an integer $t\geq1$. On successive eigenspaces $B$ is a positive scalar times a unitary onto the next space, again by both formulas. All multiplicities are the same and $t+1=1/\beta=N/\delta$.

Choose a basis at 0 and transport it successively. On the resulting copies of $\mathbb C^\delta$ the matrices take the form
\[
 A(e_j\otimes v)=\frac j{t+1}e_j\otimes v,\qquad
 B(e_j\otimes v)=\frac{\sqrt{(t-j)(j+1)}}{t+1}e_{j+1}\otimes v
\]
for $0\leq j\leq t$, with $B$ zero on the last copy. Conversely these formulas give a projection with the required traces, since $\delta t/2=r$. Its stabilizer preserves each eigenspace and acts in the same way on successive spaces. This gives the claimed quotient by compactness.

For $\beta=0$ the matrix $B$ is normal and commutes with $A$. Simultaneous diagonalization gives a list of projections in $M_2$, each of trace one, and the other partial trace gives their sum. Conversely these conditions suffice.
\end{proof}

For instance the space of balanced points of size 2 for planes in dimension 6 is $U_6/(1_3\otimes U_2)$. At half rank the corresponding space modulo $U_N$ consists of unordered lists of lines in $\mathbb C^2$ with scalar sum of projections. Indeed the multiplicities of the joint eigenvalues of $A,B$ are exactly the multiplicities of the individual projections in the list.

\section{A repeated coordinate}

How many columns of a magic unitary can we keep and still have a short test for relative inner faithfulness? There is a related question in which we add several columns at a time. Take the fundamental magic unitary $u$ of Wang's quantum permutation group $S_N^+$ \cite{Wang}, with $N\geq4$. Let $C_1,\ldots,C_s$ be the equality classes of a vector, of sizes $n_1,\ldots,n_s$. Write $[j]=a$ for $j\in C_a$. The orbit algebra is generated by
\[
 p_{ia}=\sum_{j\in C_a}u_{ij},\qquad
 \sum_a p_{ia}=1,\qquad \sum_i p_{ia}=n_a1.
\]
Indeed, for each $i$ we recover these orthogonal projections from the orbit coordinate by polynomial interpolation, as in \cite{p078}. We write $P_{ia}=\pi(p_{ia})$ for the matrices of a model. For instance, the pattern $1,\ldots,1,2$ gives the algebra of the first $N-2$ columns, since we recover the last sum by subtraction.

Put $H=\mathbb C^N$, let $W$ be the space of functions constant on each class and put $W_0=W\cap1^\perp$. Write $H_n\subset H^{\otimes n}$ for the space of tensors whose sums in each index vanish and whose entries vanish when 2 consecutive indices agree. Let $f_n$ be the orthogonal projection onto $H_n$, with $H_0=\mathbb C$.

\begin{lem}\label{magiccolumns}
The spaces $H_n$ carry the successive irreducibles $V_n$ of $S_N^+$, with $u=1+V_1$. The column spaces of the orbit are
\[
 K_n=f_n(W_0^{\otimes n})\qquad(n\geq1).
\]
In particular a tensor of coordinate differences with successive supports disjoint belongs to $H_n$.
\end{lem}
\begin{proof}
By the $SO_3$ fusion rules and the noncrossing partition description of \cite{so,nc}, $V_n$ occurs once at level $n$ and all other summands occur earlier. A noncrossing map to fewer legs has an input singleton or 2 neighbors in the same block. It therefore kills $H_n$, and the converse follows by taking the individual summation and equality maps.

More generally the inputs $\eta$ with $u^{\otimes n}\eta$ in the orbit are spanned by the images of tensors of class indicators under all noncrossing maps to $n$ legs. Indeed the indicators give all products of the generators and we can extract each irreducible copy by intertwiners. To obtain $K_n$ apply $f_n$ at the output. An output block missing the inputs is killed, by taking an innermost such block. Two outputs in the same block are likewise killed, since any intervening outputs form interior blocks. Each remaining output carries a product of class indicators. This gives $f_n(W^{\otimes n})$, with equality by the identity map. A constant on any leg is killed.
\end{proof}

Keeping 2 indices in Lemma \ref{prefix} gives a matrix on $H^{\otimes2}$, suggesting a test in degree 4. We need only its diagonal. The diagonal map need not commute with the action, since the second letter separates the 2 copies of the first. A trace removes this difficulty.

\begin{lem}\label{magicdiagonal}
Put $U=u^{\otimes2}$. Let $R=f_2Rf_2$ be a numerical matrix such that $URU^*$ has entries in $\mathcal B$, and write $d_{pq}=R_{pq,pq}$. Then $Ud$ has entries in $\mathcal B$ and
\[
 \varphi((URU^*)_{ij,ij})=\varphi((Ud)_{ij})
\]
for every tracial state $\varphi$ on $B$ and all $i,j$.
\end{lem}
\begin{proof}
The tensor with entries $R_{pq,lt}$ in the order $p,q,t,l$ is an allowed input for $u^{\otimes4}$, by reversal of the last 2 indices in the adjoint. For $p\ne q$, $l\ne q$ we claim that
\[
 R_{pq,lq}=F([p],[q],[l])+\delta_{pl}\lambda_{[p]}
\]
for some function $F$ and scalars $\lambda_a$. Indeed use the noncrossing maps on class indicators in the proof of Lemma \ref{magiccolumns}. A block meeting the inputs imposes a condition on the class of its output index. Distinct blocks can have the same label. The only possible extra equality to impose on the output labels $p,q,q,l$ is $p=l$. When the outer legs are joined, the 2 middle legs cannot reach the inputs without meeting this block, and meeting it would force $p=q$. Thus the coefficient of the equality is independent of $q$, as claimed.

For $i\ne j$ the middle factors reduce to one projection by row orthogonality and the terms with $p=q$ or $l=q$ vanish by column orthogonality. Hence
\[
 \begin{split}
 (URU^*)_{ij,ij}
 &=\sum_{pql}R_{pq,lq}u_{ip}u_{jq}u_{il}\\
 &=\sum_{abc} F(a,b,c)p_{ia}p_{jb}p_{ic}+\sum_a\lambda_a p_{ia}.
 \end{split}
\]
Here the term with $p=l$ was summed over $q$ using $\sum_q u_{jq}=1$. On the other hand $d_{pp}=0$, and for $i\ne j$ we have
\[
 (Ud)_{ij}=\sum_{ab} F(a,b,a)p_{ia}p_{jb}+\sum_a\lambda_a p_{ia}.
\]
These formulas agree under $\varphi$ by cycling $p_{ic}$ past the other factors and using $p_{ic}p_{ia}=\delta_{ca}p_{ia}$. For $i=j$ both entries vanish. In particular we have used the trace only on the orbit algebra.
\end{proof}

To see the effect of 2 equal coordinates we need a recursion. On $H_m$ let $S_i$ be the first slice at $i$, and let $E_i$ project onto its kernel, with the level understood from the argument.

\begin{lem}\label{magicrecursion}
Put $c_1=N/(N-1)$ and $c_{m+1}=(1-1/(N-c_m))^{-1}$. On $H_m$ for $m\geq1$ we have
\[
 1-E_i=c_m S_i^*S_i,\qquad \sum_i E_i=(N-c_m)1 .
\]
For $w=(w_i)\in H\otimes H_m$, putting $t=\sum_j E_j w_j/(N-c_m)$, we have $(f_{m+1}w)_i=E_i(w_i-t)$.
\end{lem}
\begin{proof}
At level one the projected coordinate vectors have squared norm $1-1/N$. The second identity follows from the first by summation. To pass to the next level we project onto the tuples with $w_i\in E_i H_m$ and $\sum_i w_i=0$. The asserted formula does this, since the discarded part is orthogonal to all such tuples. In particular $S_iS_i^*$ at the new level is $(1-1/(N-c_m))E_i$ on $H_m$. This gives the induction. All denominators are positive, since $c_m\leq2$ by induction.
\end{proof}

Assume $[1]=[2]$. In a column vector of the orbit the difference of the first 2 slices can only come from the projections $E_1,E_2$. Thus it must have a large part on these same 2 indices at the next step.

\begin{lem}\label{magicslice}
Let $e=(e_1-e_2)/\sqrt2$ and let $Q$ project onto $span(e_1,e_2)$. For $\xi\in K_n$ with $n\geq2$, write $v$ for the first slice by $e$. If $[1]=[2]$ we have
\[
 \|(Q\otimes1)v\|^2\geq\left(1-\frac2{N-2}\right)\|v\|^2,
\]
uniformly in $n$.
\end{lem}
\begin{proof}
Write $\xi=f_n w$ with $w\in W_0\otimes H_{n-1}$, so $w_1=w_2$. By Lemma \ref{magicrecursion}, $\sqrt2 v=(E_1-E_2)(w_1-t)$. Thus $v$ belongs to the sum of the ranges of $S_1^*,S_2^*$ at level $n-1$. Write
\[
 v=f_{n-1}z,\qquad z=e_1\otimes z_1+e_2\otimes z_2,
 \qquad z_i\in H_{n-2}.
\]
For $n\geq3$ we can take $z_i$ in the kernel of the first slice at $i$, since the $i$-th row of any vector in $H_{n-1}$ belongs to this kernel. The projection formula gives
\[
 \|v\|^2=\|z\|^2-\frac{\|z_1+z_2\|^2}{N-c_{n-2}}
 \geq\left(1-\frac2{N-2}\right)\|z\|^2 .
\]
At $n=2$ the same formula holds with denominator $N$, by subtracting the mean. Now use $\|v\|^2=\langle v,z\rangle=\langle (Q\otimes1)v,z\rangle$ and Cauchy-Schwarz.
\end{proof}

A partition into unions of classes is preserved by the model if, writing $A\subset W$ for its algebra of functions, we have $\pi(uf)\in A\otimes D$ for every $f\in A$. This just says that the sums of the $P_{ia}$ over each new block of classes are constant in $i$ on every new block.

\begin{thm}\label{magicblocks}
Suppose at least one coordinate value is repeated. For a matrix model of the orbit the following conditions are equivalent.
\begin{enumerate}
\item The model is relatively inner faithful.
\item There is no fixed column in degrees $1$ and $2$.
\item The only preserved partition into unions of classes is the one-block partition.
\end{enumerate}
\end{thm}
\begin{proof}
First we prove the equivalence of (2) and (3). A preserved algebra $A$ of dimension at least 2 gives a fixed projection onto $A\cap1^\perp$. Indeed the images of an orthonormal basis are again orthonormal by unitarity, and the resulting square isometry is unitary at every parameter. This projection is proper on $H_1$ since $W\ne H$. Its nonscalar part therefore gives a fixed column in degree 1 or 2, by $V_1\otimes V_1=1+V_1+V_2$.

Conversely, a fixed column of degree 1 generates a preserved algebra under pointwise operations. Suppose only degree 2 fails among these tests. Consider the algebra in $End(H_1)$ of matrices $B'$ such that $uB'u^t$ has entries in the orbit and image $B'\otimes1$, extending by zero on the constants. It is a $*$-algebra and is nonscalar by the degree 2 failure, by identifying a tensor in $H_2$ with a matrix on $H_1$. Choose in it a projection $P$ of rank $0<k\leq(N-1)/2$. Its diagonal is constant $k/N$, since the diagonal of $uPu^t$ is $u$ applied to the diagonal of $P$, and degree 1 passes.

Every permutation within the classes fixes the base point, hence commutes with $P$ by evaluation. Thus $P$ acts by zero or one on the zero-sum subspace of each class of size at least 2, since this is an irreducible summand of multiplicity one. The value 1 is impossible, since $k/N<1/2\leq1-1/n_a$ on such a class. Consequently $P$ has range in $W_0$. From $\pi(uPu^t)=P\otimes1$ the model preserves this range. Its vectors generate a nonconstant preserved algebra, since $f\to\pi(uf)$ respects pointwise products and adjoints on $W$. Every such algebra is the algebra of a partition into unions of classes.

Clearly (1) implies (2). Assume (2), and suppose $\xi\in K_n$ is a fixed unit column with $n\geq3$. Write $R$ for its density on the first 2 legs. By Lemma \ref{prefix} we have $\pi(URU^*)=R\otimes1$, where $U=u^{\otimes2}$. The first density $Tr_2 R$ is scalar on $H_1$ by the same lemma and the fusion rule for $V_1\otimes V_1$. Put $d_{pq}=R_{pq,pq}$ and let $\varphi=\tau\pi$ for a faithful trace $\tau$ on the image. Lemma \ref{magicdiagonal} gives
\[
 (id\otimes\varphi)(Ud)=d .
\]
By the sum of squares argument of Proposition \ref{test}, $\pi(Ud)=d\otimes1$. Since only degrees 0, 1 and 2 occur in $U$, the vector $d$ is invariant. Thus it is constant off the diagonal, by ordinary permutations. Taking traces gives
\[
 Tr_2 R=\frac{f_1}{N-1},\qquad d_{pq}=\frac{1-\delta_{pq}}{N(N-1)} .
\]
Take $[1]=[2]$ after reordering. For the slice and projection of Lemma \ref{magicslice} we obtain
\[
 \|v\|^2=\frac1{N-1},\qquad
 \|(Q\otimes1)v\|^2=\frac{d_{12}+d_{21}}2=\frac1{N(N-1)}.
\]
Indeed the entries of $\xi$ with the first 2 indices equal vanish. For $N\geq5$ this is impossible, since $1-2/(N-2)>1/N$.

At $N=4$ we argue directly. Constants and the pattern $3,1$ are immediate since $f_n$ kills constants and adjacent repetitions of the singleton. For $2,2$ use classes $\{1,2\},\{3,4\}$ and write $P_i=P_{i1}$. The only possible fixed input is a multiple of $f_n1_{\{1,2\}}^{\otimes n}$. Testing against the tensor alternating $e_1-e_3,e_2-e_4$ gives
\[
 (P_1-P_3)(P_2-P_4)(P_1-P_3)\ldots=1
\]
with $n$ factors. These are self-adjoint contractions, so the first factor squares to 1. This gives $P_1+P_3=1$ since $(P_1-P_3)^2+(P_1+P_3-1)^2=1$. The same holds for any cross pair. Thus the original partition is preserved, contradicting (3).

For $1,1,2$ take the singletons to be $1,2$ and denote their columns by $P_i,Q_i$. The space $K_n$ is spanned by the projections under $f_n$ of the 2 alternating tensors in $e_1,e_2$, since constants and consecutive repetitions are killed. Write $a,b$ for the coefficients of $\xi$ in this family, say $|a|\geq|b|$ after interchanging the singletons. Testing against the same alternating differences as above gives
\[
 a1=a(P_1-P_3)(Q_2-Q_4)\ldots+b(Q_1-Q_3)(P_2-P_4)\ldots .
\]
Evaluate at any parameter and take normalized trace. Write the first word as $ABC$, with $A=P_1-P_3$, $B=Q_2-Q_4$ and $C$ the remaining contraction. Put $E=A^2$, $F=B^2$, both projections. Since $EA=A$, we obtain
\[
 |tr(ABC)|=|tr(ABCE)|\leq\|AB\|_2\|CE\|_2
 \leq\sqrt{tr(EF)tr(E)}\leq\frac{tr(E)+tr(F)}2 .
\]
Equality forces $E=F$ by $tr(EF)\leq tr(F)$ and the arithmetic-geometric mean inequality. The projections for the second word are $1-F,1-E$, so the 2 upper bounds add to one. Hence the first bound must be attained, giving $P_1+P_3=Q_2+Q_4$. Interchanging $3,4$ gives the other equality. Thus $(P_1+Q_1)+(P_j+Q_j)=1$ for $j=3,4$. Summing the 2 columns now shows that $P_i+Q_i$ is constant on each of $\{1,2\},\{3,4\}$, again contradicting (3).
\end{proof}

Having at least one repeated coordinate is essential. For distinct coordinates the orbit is the group itself. The family of all ordinary permutations passes the first 2 tests, by double transitivity, but factors through $S_N$.

For a repeated coordinate the slice estimate is uniform over the degrees, giving a rate for the associated walk. For convergence on finite quantum groups see McCarthy \cite{mcc}.

\begin{cor}
Suppose $N\geq5$ and at least one coordinate value is repeated. For every relatively inner faithful model and every faithful trace on its image, the powers of the convolution operator converge exponentially in $L^2$ operator norm to the projection onto the constants.
\end{cor}
\begin{proof}
For $n\geq2$ use $a=V_2$ in Proposition \ref{gaptest}. By Lemma \ref{magicslice} the density of every unit input in $K_n$ satisfies
\[
 Tr((ee^*\otimes Q)R)\geq
 \left(1-\frac2{N-2}\right)Tr((ee^*\otimes1)R).
\]
The normalized identity on $H_2$ violates this closed inequality, since its partial trace is scalar on $H_1$ and its diagonal is constant off the diagonal by permutation symmetry. Hence its distance from the allowed densities has a positive lower bound depending only on $N$. At $n=1$ the first density has rank one and we take $a=V_1$. The proposition applies with the list $V_1,\ldots,V_4$.
\end{proof}

\section{Universal models of quantum permutations}

For the orbit of a vector the choice of functions on which to impose balance matters. For example, 3 colors may be encoded by the numbers $0,1,2$. Matching the mean of this one coordinate need not match the frequencies of the colors. We take the space
\[
 V=span\{1,p_{ia}\mid 1\leq i\leq N,\ 1\leq a\leq s\}.
\]
This is the sum of the spaces of functions of one coordinate at a time, independent of the distinct values used to name the classes. The same choice works for the joint equality classes of a list of vectors, by interpolation on the finite set of row values. These classes describe the input vector. For the orbits and orbitals of a quantum permutation group on its underlying finite set see Lupini, Man\v cinska and Roberson \cite{lmr}.

\begin{defn}
A point $\pi:B\to M_K(\mathbb C)$ is balanced on $V$ when $tr\,\pi=h$ on $V$, or equivalently
\[
 tr(P_{ia})=\frac{n_a}N
\]
for every $i,a$. Put $m=\gcd(n_1,\ldots,n_s)$ and $d=N/m$. We call $K/d$ the height of the point.
\end{defn}

Indeed $h(u_{ij})=1/N$ and integral ranks require $N\mid K n_a$ for all $a$, which is equivalent to $d\mid K$. For height $l\geq1$ let $Y_{ld}$ be the compact space of balanced points of size $ld$, with the topology of convergence on the generators. The universal model is evaluation on this space. We use genuine representations of the orbit algebra throughout. In the case of distinct coordinates we recover the universal flat model at height 1 and its higher rank versions of \cite{p052,p061}.

\begin{thm}\label{magicbalance}
For every equality pattern and every height $l\geq1$, the universal balanced model exists and is relatively inner faithful. In fact there is a single relatively inner faithful balanced point of size $ld$. If at least one coordinate value is repeated, this point can be taken diagonal. Thus the least possible size in both problems is
\[
 d=\frac N{\gcd(n_1,\ldots,n_s)}
\]
even when some of the classes are singletons.
\end{thm}
\begin{proof}
A point passing the test suffices for the universal model, and taking identical copies of the point gives all heights. For distinct coordinates the orbit is the whole group. Here relative inner faithfulness agrees with ordinary inner faithfulness by \cite{p075}. We use the flat model results of \cite{p034,p052}, in particular the single rational flat point of \cite{p052} valid also at $N=4$.

Suppose a coordinate value is repeated. Take the direct sum of evaluations at $d$ ordinary permutations $g_t$. To pass Theorem \ref{magicblocks} it suffices that these permutations together with the permutations within classes generate $S_N$. Indeed a preserved partition into unions of classes would be preserved by this whole group. Besides the one-block partition only the partition into singletons is preserved by $S_N$, and a repeated class rules this out.

Order the classes consecutively. If $m=1$ use all cyclic shifts. These give balance, and conjugating a transposition of 2 neighbors in a repeated class gives all adjacent transpositions. If $m\geq2$, divide each class into consecutive blocks of size $m$, denoting all these blocks by $B_j$ with indices modulo $d$. Mark one element in each block. Form $B'_j$ by replacing its marked element by the marked element of $B_{j+1}$. For each $t$ choose a permutation sending $B_j$ to $B'_{j+t}$ for all $j$. Each index then receives each class $C_a$ exactly $n_a/m$ times. The generated group contains all transpositions within the $B_j$ and, by conjugation by $g_0$, within the $B'_j$. Their graph is connected, giving the result.
\end{proof}

A universal model can be relatively inner faithful even when some of its points fail. The distinction can be read off from the sizes of the classes.

\begin{thm}\label{magicall}
Suppose some coordinate value is repeated. Every balanced point is relatively inner faithful if and only if the classes cannot be grouped into $t\geq2$ blocks of equal size. If such a grouping exists, at every height there are diagonal balanced points of both kinds.
\end{thm}
\begin{proof}
Suppose a balanced point fails. By Theorem \ref{magicblocks} there are preserved blocks $B_1,\ldots,B_t$ with $t\geq2$, each a union of classes. Write $b_i=|B_i|$. By preservation, the following projection does not depend on the choice of $k\in B_i$,
\[
 V_{ij}=\sum_{C_a\subset B_j}P_{ka}.
\]
By balance and the column sums we have
\[
 tr(V_{ij})=\frac{b_j}N>0,\qquad \sum_i b_i V_{ij}=b_j1 .
\]
Thus $b_i V_{ij}\leq b_j1$ with $V_{ij}\ne0$, giving $b_i\leq b_j$ for every $i,j$.

Conversely, given $t$ equal blocks, subdivide the original classes into sets of $m$ elements. Each block contains exactly $d/t$ such sets. Index the sets by $\mathbb Z_t\times\mathbb Z_{d/t}$, with the first index specifying the block. The $d$ translations lift to permutations of the $N$ points by keeping the position within each set. Their direct sum is balanced since each index receives each class exactly $n_a/m$ times. The given grouping is preserved, so this point fails. Repetition and Theorem \ref{magicbalance} finish the proof.
\end{proof}

For example, the patterns $3,2,1$ and $4,1,1$ in 6 points both have $d=6$. The former has the grouping $3=2+1$ and hence admits a balanced point which fails the test, whereas every balanced point for the latter works. In prime dimension all balanced points work as soon as a coordinate is repeated.

\medskip
\noindent\textbf{The second moments.}
Take now the words of length at most 2 in the projections $p_{ia}$. Even a vector with many different coordinates admits points with the prescribed moments, obtained using ordinary permutations.

\begin{prop}\label{magicsecond}
Suppose some coordinate is repeated. Every point balanced up to order $2$ in the projections is relatively inner faithful, and its size satisfies
\[
 K^2\geq 1+(N-1)(s-1).
\]
The uniform list of all permutations gives such a point.
\end{prop}
\begin{proof}
By Lemma \ref{magiccolumns}, every allowed column of degrees 1 and 2 has entries in the indicated span, by applying $f_1,f_2$ to products of the generators. Hence both tests pass. On $V=span(1,p_{ia})$ the matrix point is an isometry for the Haar and normalized trace inner products, by applying balance to $b^*c$ with $b,c\in V$. By Peter-Weyl orthogonality the dimension of $V$ is $1+\dim(H_1)\dim(W_0)$, giving the bound. The Haar moments of 2 entries of $u$ are the classical ones, since the invariant spaces of $u^{\otimes2}$ coincide. This proves the assertion about permutations.
\end{proof}

\medskip
\noindent\textbf{Half of the points.}
Choose a set $I$ of size $N/2$ with $N\geq4$ even. We balance the projections $p_i=\sum_{j\in I}u_{ij}$ and their products up to a given order. How many ordinary translates of $I$ do we need? Let $c_q$ denote the least matrix size for commuting points at order $q$, allowing repetitions.

\begin{thm}\label{hadamard}
We have $c_1=2$ and $c_q=\infty$ for $q\geq4$. At orders $2,3$ every commuting size is a multiple of $2(N-1)$, and
\[
 c_3=2(N-1)\quad\Longleftrightarrow\quad
 \text{there is a real Hadamard matrix of order }N .
\]
In this case $c_2=c_3$. At order $3$ the minimizing lists at this size consist exactly of the nonconstant rows of a normalized Hadamard matrix and their negatives, written as subsets by taking the positive signs.
\end{thm}
\begin{proof}
A commuting point is a list of $K$ subsets of size $N/2$, by simultaneous diagonalization and $\sum_i p_i=N/2$. Conversely every such list comes from permutations. At order one take a complementary pair. For orders up to 3 the invariant moments equal those of a uniformly random half of the points. Indeed every partition on at most 3 points is noncrossing, so the Haar projections for $S_N$ and $S_N^+$ agree in these lengths.

At order 2, the number of occurrences of each index is $K/2$ and that of each pair of distinct indices is
\[
 \frac{K(N-2)}{4(N-1)} .
\]
As $\gcd(N-1,N-2)=1$, we have $N-1\mid K$, and $K$ is even. This gives the divisibility. When $K=2(N-1)$ we get exactly the $2$-$(N,N/2,N/2-1)$ designs, with multiplicities allowed.

Write $v_a\in\{1,-1\}^N$ for the rows of signs, using the coordinates $2p_i-1$. Order 3 amounts to
\[
 \sum_a v_a=0,\qquad
 \sum_a v_av_a^t=\frac{KN}{N-1}P_{1^\perp},\qquad
 \sum_a v_a^{\otimes3}=0 .
\]
Indeed the law is symmetric under complementation, and the covariance is scalar on $1^\perp$ by permutation symmetry. For a fixed row $v$ put $x_a=\langle v,v_a\rangle/N$. We obtain
\[
 \sum_a x_a^2(1+x_a)=\frac K{N-1}.
\]
All terms are positive or zero and the row itself contributes 2. At equality $K=2(N-1)$ each other term vanishes, so $x_a=0$ or $-1$. The sum of squares is 2, hence there is exactly one opposite row. Taking one row from each pair and adjoining the row of ones gives a Hadamard matrix. Conversely, after normalizing a Hadamard matrix, take both signs of each row except the first. Orthogonality gives the covariance and the odd sums vanish.

Finally place 2 disjoint magic blocks of size 2 in $u$, each using one column in $I$ and one outside, and use the identity elsewhere. On the blocks use
\[
 \begin{pmatrix}P&1-P\\1-P&P\end{pmatrix},\qquad
 \begin{pmatrix}Q&1-Q\\1-Q&Q\end{pmatrix}
\]
with $P,Q$ noncommuting projections. Thus some $[p_i,p_j]$ is a nonzero polynomial. Its squared absolute value has strictly positive Haar integral and vanishes at every commuting point. This excludes order 4.
\end{proof}

The order 3 construction is the usual Hadamard design, see Assmus and Key \cite{ak}. In the Sylvester case we recover the affine hyperplanes of $\mathbb F_2^l$. At order 2 the situation changes in 2 ways.

\begin{prop}\label{hadexamples}
At $N=6$ we have $c_2=10$ and $c_3=20$. At $N=12$ there is a minimizing list at order $2$ from which even after sign changes no $11$ pairwise orthogonal rows can be extracted.
\end{prop}
\begin{proof}
On $\mathbb Z_5\cup\{\infty\}$ take the 10 triples
\[
 \{\infty,j,j+1\},\qquad \mathbb Z_5-\{j,j+2\}\qquad(j\in\mathbb Z_5).
\]
Each index occurs 5 times. Each pair containing $\infty$ occurs twice. An adjacent finite pair occurs once in each family, and a nonadjacent one occurs twice in the second. At order 3 each individual triple must occur with frequency $1/20$, which proves the first assertion.

On $\mathbb Z_{11}\cup\{\infty\}$ take the 11 translates of $A$ with $\infty$ adjoined, and the complements in $\mathbb Z_{11}$ of the 11 translates of $B$, where
\[
 A=\{0,1,2,3,8\},\qquad B=\{0,1,4,6,8\}.
\]
For $j=1,\ldots,5$ the sizes of $A\cap(A+j)$ and $B\cap(B+j)$ are respectively
\[
 (3,2,2,1,2),\qquad (1,2,2,3,2).
\]
Thus every finite pair occurs $4+1=5$ times, and the same holds for pairs containing $\infty$. Each point occurs 11 times. Consecutive translates in each family give subsets intersecting in 4 or 2 points respectively, whereas orthogonality requires 3. Hence at most 5 rows can be selected in each family.
\end{proof}

Thus a given minimal list at order 2 need not supply a Hadamard matrix. For $4\mid N$ it remains interesting to compare existence of such a list with existence of a Hadamard matrix of the same order.

\medskip
\noindent\textbf{Allowing noncommuting projections.}
There is a direct connection here with the order 3 problem for the spheres. Write $S_i=2\pi(p_i)-1$. At order 2 the Gram matrix for the normalized trace is $N P_{1^\perp}/(N-1)$. Choose an orthonormal basis $e_a$ of the real space $1^\perp$ and put
\[
 A_a=\frac1{\sqrt N}\sum_i (e_a)_i S_i,\qquad 1\leq a\leq N-1 .
\]
Then $\sum_a A_a^2=1$, since $\sum_i S_i=0$ and $S_i^2=1$. The covariance is $1_{N-1}/(N-1)$ and the traces vanish. At order 3 all the triple traces vanish too. Thus we get a free real sphere point balanced to the same order. In particular $2(N-1)\leq K^2$ at order 3 by Theorem \ref{freecubic}.

For $N=4$ the least sizes at orders 2 and 3 are respectively 2 and 4. In the plane model used below for the pattern $2,2$, take the imaginary unit $gc_2g^{-1}$ with 3 equal coordinates. The squared overlaps of distinct lines are $1/3$, giving normalized traces of products $1/6$. The 4 projections divided by 2 form the tetrahedral symmetric informationally complete measurement of Renes, Blume-Kohout, Scott and Caves \cite{sic}. Taking also the complementary point by exchanging the 2 classes gives order 3 at size 4. This is optimal since $K$ is even and $K^2\geq6$.

Returning to arbitrary models, the test for 2 colors has a particularly simple form.

\begin{cor}\label{twomagic}
Let $I$ have size $1\leq k<N$, put $P_i=\pi(\sum_{j\in I}u_{ij})$ and use the orbit of $1_I$. A model fails to be relatively inner faithful precisely when, for a single projection $F\in D$, we have
\[
 P_i=F\quad(i\in I),\qquad P_j=1-F\quad(j\notin I).
\]
Unless $N=2k$ this forces $F=1$.
\end{cor}
\begin{proof}
The only partition to test is the original one. Preservation gives constant projections $F,G$ on the 2 classes, with $kF+(N-k)G=k1$. If $F\ne1$, the equation $G=k(1-F)/(N-k)$ requires $k=N-k$. If $F=1$ we get $G=0$. The converse follows by preservation.
\end{proof}

At half size the set and its complement give a balanced diagonal point of size 2 which fails. Replacing the set by another of the same size meeting both classes, and again taking its complement, gives a relatively inner faithful point. In all the successful cases above the convolution powers converge to the invariant integral without averaging, by \cite{p075}, since the nontrivial $V_n$ have dimension greater than one.

\section{Stationary sizes}

We now ask for the invariant integral itself as an average of normalized traces. In this problem even the matrix size can be an obstruction.

We can work inside the reduced algebra of the acting group. This gives the same stationary sizes as the full realization. Indeed on the support of a stationary measure the model kills the trace kernel, by applying stationarity to $b^*b$ and using continuity. Conversely one can compose with the reduction map.

We first record a useful observation about the size of a model, related to the subhomogeneity test of \cite{p052}.

\begin{lem}\label{stationaryblocks}
Suppose that a separable $C^*$-algebra has a faithful stationary model of size $d$ whose evaluations are irreducible almost everywhere. Then every stationary size for the same state is divisible by $d$.
\end{lem}

\begin{proof}
We can assume $d>1$. Any pure state extends to a pure state of the ambient matrix algebra over the parameter space, by taking an extreme point of its extensions. Thus every irreducible representation occurs inside an evaluation and has dimension at most $d$. Let $J$ be the closed ideal generated by all values of the standard alternating polynomial of degree $2d-2$. By the Amitsur--Levitzki theorem \cite{al} this ideal vanishes in every smaller irreducible representation and maps onto $M_d$ in dimension $d$. Indeed on the list formed by writing $e_{jj},e_{j,j+1}$ successively for $j=1,\ldots,d-1$ only the displayed order gives a nonzero product.

A positive contractive sequential approximate unit of $J$ therefore has integrals tending to 1, by dominated convergence in the given model. In size $K$ with $d$ not dividing $K$, each evaluation has a smaller summand, so these integrals are at most $1-1/K$. This proves the claim.
\end{proof}

Freslon, Taipe and Wang \cite{ftw} have shown that the only nontrivial ergodic action of $S_N^+$ on a classical compact space for $N\geq4$ is the defining action. For our vector orbits at $N\geq5$ the same list results if we allow arbitrary finite matrix size in the stationary problem. We keep the notation of the classes $C_a$ of a vector.

\begin{thm}\label{magicstationary}
For $N\geq5$ the only vector orbits of $S_N^+$ admitting a stationary matrix model are the point and the orbit of a singleton, both of least size $1$. For $N=4$ the least stationary sizes are
\[
\renewcommand{\arraystretch}{1.27}
\begin{array}{|c|c|c|c|c|c|} \hline
 \text{Class sizes}&4&3,1&2,2&2,1,1&1,1,1,1\\ \hline
 \text{Least size}&1&1&2&4&4\\ \hline
\end{array}
\]
and the allowed sizes are all multiples of the indicated one.
\end{thm}
\begin{proof}
A singleton and its complement give the algebra of a single column, hence the ordinary set of $N$ points. Apart from this case and constants there is a union $I$ of classes with $2\leq |I|\leq N-2$. Suppose $N\geq5$. By taking the complement if necessary we may assume that there are at least 3 indices outside $I$.

Choose 2 disjoint blocks of sizes 2 and 3, each meeting $I$ in one point. On each block put the magic matrix of a cyclic permutation group, and use the identity elsewhere. More explicitly, on a block of size $l$ take the circulant magic matrix whose first column consists of the spectral projections of the generator of $\mathbb Z_l$, placing the index in $I$ first. We can do this over the group algebra of $\mathbb Z_2*\mathbb Z_3$, using a different free factor for each block. The images of the sums $\sum_{j\in I}u_{ij}$ then generate the whole group algebra.

A stationary model of size $K$ would impose the standard polynomial identity of degree $2K$ on the polynomial orbit, by faithfulness of Haar on polynomials and the Amitsur--Levitzki theorem \cite{al}. The identity would pass to the group algebra. But writing $a,b$ for the generators, the words $ab,ab^2$ generate a free semigroup by the reduced word rule. Choose $2K$ different words of the same length in these 2 letters. All their ordered products in the alternating sum are distinct, a contradiction.

For $N=4$ use the Pauli model of \cite{pauli}. In the complexified quaternions, with orthonormal basis $c_1=1,c_2,c_3,c_4$ given by the quaternion units, $u_{ij}$ is projection onto the line of $c_i g c_j$. The normalized trace integrated over the unit quaternions $g$ gives Haar, and the model is faithful. We can put any 2 singleton columns first, by translation.

The first 2 columns are the projections onto 2 orthonormal bases. After right multiplication by $g^{-1}$ the bases are $c_i$ and $c_i v$ with $v=gc_2g^{-1}$. The 3 imaginary coordinates of $v$ are almost surely nonzero. Thus all overlaps off the diagonal are nonzero. Any operator commuting with the 2 families is diagonal in both bases, and its eigenvalues agree along every nonzero overlap. The bipartite graph obtained by deleting the matching from the complete bipartite graph on $4+4$ vertices is connected, so the commutant is scalar. Lemma \ref{stationaryblocks} applies with $d=4$.

For $2,2$ add the first 2 columns. Each resulting plane is invariant under right multiplication by $c_2$ before the preceding change of basis. The 2 eigenspaces for the eigenvalues $\pm i$ are fixed complex planes. On each of them we obtain rank one projections. To see that the first 2 of these projections generate $M_2$, take their unit vectors
\[
 \frac{c_jg\mp i c_jg c_2}{\sqrt2},\qquad j=1,2 .
\]
The absolute value of their scalar product is the absolute value of the $c_2$ coordinate of $gc_2g^{-1}$, strictly between 0 and 1 almost surely. Hence each restriction is irreducible almost everywhere. Using both planes with equal weights gives a faithful stationary model of size 2. Lemma \ref{stationaryblocks} finishes the proof.
\end{proof}

For instance, on the orbit of a triple in 6 points we can recover integration by walking with a balanced diagonal model of size 2, whereas no fixed finite matrix size gives stationarity, even with arbitrary parameters.

\begin{cor}
With balance on the $p_{ia}$ the least stationary size on the singleton orbit is $N$. The other minima, including infinite ones, are unchanged. At $N=4$ the $5$ balanced minima in the order of Theorem \ref{magicstationary} are $1,4,2,4,4$.
\end{cor}
\begin{proof}
The uniform list of $N$ points is balanced and stationary for a singleton, and the rank of each projection forces divisibility by $N$. The size 4 Pauli model is flat, and the 2 plane restrictions in the case $2,2$ give rank one projections at size 2. These stationary models are therefore already balanced.
\end{proof}

\medskip
\noindent\textbf{The next 2 moments.}
The same plane model lets us go beyond the point where all commuting models disappear. Take the orbit of a pair in 4 points and denote its 4 projections by $p_j$. Write $s_j=2p_j-1$. Since the sum of the $s_j$ is zero, we can change coordinates by the Hadamard matrix of order 4 and write
\[
 \begin{pmatrix}s_1\\s_2\\s_3\\s_4\end{pmatrix}
 =
 \begin{pmatrix}
 1&1&1\\1&-1&-1\\-1&1&-1\\-1&-1&1
 \end{pmatrix}
 \begin{pmatrix}a\\b\\c\end{pmatrix}.
\]
Squaring and using orthogonality of the signs gives $a^2+b^2+c^2=1$ and pairwise anticommutation. In particular $a^2,b^2,c^2$ are central.

\begin{thm}\label{pentamoments}
For the orbit of a pair under $S_4^+$ the least sizes of points matching all moments up to order $q$ are
\[
\renewcommand{\arraystretch}{1.27}
\begin{array}{|c|c|c|c|c|c|} \hline
 q&1&2&3&4&5\\ \hline
 k_{ex}&2&2&4&6&6\\ \hline
\end{array}
\]
and the least sizes for relative inner faithfulness are the same.
\end{thm}
\begin{proof}
We already have the first 3 columns by Section 9. To compute the other 2, restrict to a plane on which right multiplication by $c_2$ equals $\epsilon i$, with $\epsilon=\pm1$. Write $L_v$ for left multiplication by the imaginary unit
\[
 v=gc_2g^{-1}=x c_2+y c_3+z c_4 .
\]
Then $s_1=-\epsilon iL_v$ on this plane. Indeed $L_v$ agrees with right multiplication by $c_2$ on the span of $g,gc_2$, and has opposite sign on the orthogonal complement, as is seen by left multiplying by a perpendicular imaginary unit. Conjugating by $L_{c_j}$ gives $s_j$. Hence $a,b,c$ are the 3 anticommuting symmetries $-\epsilon iL_{c_j}$ for $j=2,3,4$ multiplied respectively by $x,y,z$.

Under Haar integration $(x,y,z)$ is uniform on the ordinary sphere in $\mathbb R^3$. Thus for $D=(a^2,b^2,c^2)$ we have
\[
 h(D_j)=\frac13,\qquad h(D_j^2)=\frac15,\qquad h(D_jD_l)=\frac1{15}\quad(j\ne l).
\]
Indeed a coordinate is uniform on $[-1,1]$ and $\sum_j D_j=1$. The Gram matrix of the $D_j$ is invertible. A point of order 4 therefore has at least 3 joint eigenspaces for the central squares. If its size is less than 6 one space has dimension one. On it anticommutation forces 2 coordinates to vanish, so one $D_j$ is 1 there. Its second moment is at least $1/K>1/5$, a contradiction.

For the converse put $t=(1+1/\sqrt5)/2$. Use 3 plane evaluations with squared coordinates
\[
 (t,1-t,0),\qquad (0,t,1-t),\qquad (1-t,0,t).
\]
Since $t(1-t)=1/5$, the required first and second moments of the squares hold. By anticommutation any word reduces up to sign to powers of the squares times one of $1,a,b,c,ab,bc,ca,abc$. The single and double products of distinct generators have trace zero on each plane. The triple product vanishes at the chosen points and has zero integral even after multiplication by any polynomial in the squares, by sign symmetry. This gives every moment through order 5. All points from order 2 on pass the test by Proposition \ref{magicsecond}.
\end{proof}

The 3 triples above also explain why the fifth moments cost nothing extra. The construction places the nodes on the edges of the triangle of squared coordinates. It cannot work at order 6 since $a^2b^2c^2$ has strictly positive integral.

\section{Twisted rotations}

How large a matrix do we need to integrate the orbit of a vector? For ordinary rotations the answer is always 1. For twisted rotations we will see the size of the support of the vector, and at one particular orbit the answer will drop from $2^{N-1}$ to 1.

We use the twists $\bar G=\bar O_N,\bar U_N$ of $G=O_N,U_N$ by the diagonal signs, with $N\geq2$. Thus the entries of $u$, with arbitrary adjoints, anticommute at distinct positions in the same row or column, and commute otherwise. Take a unit vector $\xi$, real for $O_N$ and complex for $U_N$, and write
\[
 z_i=\sum_j u_{ij}\xi_j,\qquad B_\xi=C^*(z_1,\ldots,z_N).
\]
Let $s$ be the size of the support of $\xi$. By reordering and diagonal conjugation we can suppose that the first $s$ entries are positive and the others vanish. Call a unit vector flat when all $N$ absolute values are equal.

It will be enough to recover the individual Clifford products at almost every ordinary rotation.

\begin{thm}\label{twistedstationary}
For the orbit algebra $B_\xi$ the stationary sizes are precisely the positive multiples of
\[
 d=2^{\lfloor(N+s-1)/2\rfloor},
\]
with one exception. For $\bar O_N$ and a flat vector the orbit is the ordinary cube and every size is stationary.
\end{thm}
\begin{proof}
Use 2 mutually commuting families $c_1,\ldots,c_N$ and $d_1,\ldots,d_s$ of Clifford generators, each consisting of pairwise anticommuting self-adjoint unitaries. For the algebra $F_s$ of the first $s$ columns we have the model
\[
 u_{ij}(g)=g_{ij}c_id_j,\qquad g\in G,\quad j\leq s.
\]
We integrate with ordinary Haar measure and the Clifford trace extracting the constant coefficient. Indeed the signs from ordering the 2 lists give the twisting formula of \cite{p078}, and ordinary integration kills every monomial of odd degree in any row or column. The trace is faithful and Haar measure has full support, giving a faithful model of the reduced algebra.

The products $c_id_j$ generate the span of Clifford monomials having the same parity on both sides. By \cite{p082} this algebra is $M_d$ for $N+s$ odd and $M_d\oplus M_d$ for $N+s$ even, with equal trace weights in the latter case. Thus we have a stationary model of size $d$, taking both blocks on separate copies of $G$ when necessary.

First suppose that the vector is real and flat and that the group is orthogonal. Orthogonality of the rows gives $z_i^2=1/N$ and the commutator formula below gives commutativity. Diagonal signs give every vertex of the cube. The invariant measure on these vertices gives the scalar model.

In the remaining cases write $D_i=\sum_{j\leq s}g_{ij}\xi_jd_j$. The point is that $z_i(g)=c_iD_i$ gives, for $i\ne k$,
\[
 [z_i(g),z_k(g)]=2\left(\sum_{j\leq s}g_{ij}g_{kj}\xi_j^2\right)c_ic_k.
\]
For unequal squared coordinates the scalar is nonzero almost everywhere. Indeed we can mix 2 unequal coordinates by a plane rotation in the indicated rows, after a permutation. Row signs take care of both components of $O_N$, and we conclude by real analyticity. For $U_N$ we can first introduce column phases, so the argument works even in the flat case.

At such a $g$ we recover all $c_ic_k$, hence all $c_aD_i$. Since the first $s$ columns of $g$ are independent and $\xi_j\ne 0$ for $j\leq s$, we recover every $c_ad_j$. Thus each block remains irreducible on $B_\xi$. Lemma \ref{stationaryblocks} gives necessity, and repetition gives sufficiency.
\end{proof}

The exceptional evaluations, which were negligible for integration, are of interest too. We can describe exactly which dimensions they supply.

\begin{prop}\label{components}
Outside the flat orthogonal case the irreducible dimensions of $B_\xi$ are all the powers of $2$ from $1$ to $d$.
\end{prop}

\begin{proof}
Every irreducible occurs as a summand of some evaluation, by pure state extension. At a fixed $g$ let $W_i\subset\mathbb R^s$ be spanned by the real and imaginary parts of $(g_{ij}\xi_j)_{j\leq s}$. Writing $D(w)=\sum_j w_jd_j$, our algebra at $g$ is generated by the $c_iD(w)$ with $w\in W_i$. Discard the zero spaces and join $i,k$ when $W_i,W_k$ are not orthogonal. The commutator along an edge gives $c_ic_k$ up to a nonzero scalar. By multiplication along paths we obtain all such pairs inside each connected component $C$.

Thus in $C$ we have all $c_aD(w)$ with $a\in C$ and $w\in\sum_{i\in C}W_i$. Put $s_C=\dim\sum_{i\in C}W_i$. The spaces for different components are orthogonal. Choosing orthonormal bases in them, we get commuting algebras whose tensor product embeds by linear independence of the Clifford monomials. The preceding block calculation therefore gives the common irreducible dimension at $g$ as
\[
 \prod_C 2^{\lfloor(|C|+s_C-1)/2\rfloor}.
\]
In particular only powers of 2 occur, and we already have the upper bound $d$.

For the converse, order the indices starting with a positive coordinate and then one of different weight if available. Mix the first $k$ indices by a generic element of $O_k$ or $U_k$, leaving the others alone. For $k\geq2$ the first $k$ rows form a single component by the commutator calculation. The first $k$ rows, restricted to the $t_k$ nonzero coordinates in this block and multiplied by their weights $\xi_j$, span $\mathbb C^{t_k}$ by column independence. Thus their real and imaginary parts span $\mathbb R^{t_k}$. The other active rows are singletons contributing a factor 1. Thus the exponent is $\lfloor(k+t_k-1)/2\rfloor$, also for $k=1$. It starts at zero and increases by at most one at each step, as desired.
\end{proof}

\medskip
\noindent\textbf{The quotient by the stabilizer.}

Let $H_\xi$ be the quantum subgroup of $\bar G$ fixing $\xi$ and let $A_\xi=C_r(\bar G/H_\xi)$. By \cite{p078} we have $B_\xi=A_\xi$ precisely when the positive weights $|\xi_j|^2$ are distinct, with our convention on phases. What becomes of the stationary size when several weights coincide?

\begin{thm}\label{twistedquotient}
The stationary sizes of $A_\xi$ are exactly the multiples of $2^{\lfloor(N+s-1)/2\rfloor}$. This holds also for the flat real vector.
\end{thm}

\begin{proof}
By the stabilizer and frame results of \cite{p078} we have
\[
 B_\xi\subset A_\xi\subset F_s.
\]
Indeed the stabilizer contains the twisted group on the zero coordinates, and acts on each class $J$ of equal positive weights by ordinary permutations. Thus $A_\xi$ contains the elements
\[
 \sum_{j\in J}(u_{ij}^*u_{ij})^m u_{ij},\qquad 0\leq m<|J|.
\]
At a fixed $g$ the coefficients multiplying $u_{ij}(g)$ are $|g_{ij}|^{2m}$. Almost surely, in each row the entries have distinct nonzero absolute values, again by real analyticity. Vandermonde inversion recovers every $u_{ij}(g)$ with $j\leq s$. Thus the model of $F_s$ remains irreducible on $A_\xi$ almost everywhere in each block. Lemma \ref{stationaryblocks} gives the result.
\end{proof}

For instance take $\xi=(1,\ldots,1)/\sqrt N$ and $\bar G=\bar O_N$. The orbit consists of $2^N$ ordinary points, whereas integrating over $\bar O_N/S_N$ requires matrices of size $2^{N-1}$, just as for $\bar O_N$ itself. Changing the last 1 to 2 and normalizing again, for $N\geq3$ we still have a proper inclusion, but now both sides require matrices of size $2^{N-1}$.

\medskip
\noindent\textbf{Several observations.}
What if we observe a whole family of vectors at once? The vectors can have different supports and there is no reason to assume that the equality classes of their weights are compatible. Nevertheless we can read off the stationary size without computing their common stabilizer.

Let $E\ne0$ be a real subspace of $\mathbb R^N$ for $\bar O_N$ or a complex subspace of $\mathbb C^N$ for $\bar U_N$. Put
\[
 S=\{j\mid \xi_j\ne0\text{ for some }\xi\in E\},\qquad s=|S|.
\]
Write $B_E$ for the orbit algebra generated by all the $u\xi$ with $\xi\in E$ and $A_E$ for the quotient algebra by the subgroup fixing $E$ pointwise.

\begin{cor}
The least stationary sizes of $B_E$ and $A_E$ are both $2^{\lfloor(N+s-1)/2\rfloor}$ unless we are in the orthogonal case and $E$ is a line spanned by a flat vector. In this last case the respective minima are $1$ and $2^{N-1}$. In all cases every stationary size is a multiple of the corresponding minimum.
\end{cor}
\begin{proof}
A finite union of proper linear subspaces cannot cover $E$. Thus we can choose a unit vector $\xi\in E$ of support $S$. In the real case we can, in addition, avoid all the sign lines unless $E$ is itself a sign line. After a permutation we have
\[
 B_\xi\subset B_E\subset A_E\subset F_s.
\]
Indeed the stabilizer contains the twisted group on the inactive coordinates. The model of $F_s$ restricts to both middle algebras, whereas every stationary model of either middle algebra restricts to $B_\xi$. Theorem \ref{twistedstationary} therefore gives both bounds including divisibility. For a sign line we already have the calculation for a single vector.
\end{proof}

For example, consider 2 different sign lines, represented by unit vectors $\xi,\eta$. Each observation by itself takes only $2^N$ ordinary values. Their joint orbit has least stationary size $2^{N-1}$. To see the change directly, take a linear combination $\xi+t\eta$ with $0<t<1$. Before normalization its absolute coordinates take the 2 values
\[
 \frac{1+t}{\sqrt N},\qquad \frac{1-t}{\sqrt N}.
\]
Thus one observation already requires the full matrix size, as soon as we can superpose the 2 original observations. This happens no matter how few signs have been changed.

\section{Universal models for twisted rotations}

Take a vector with $N$ different positive coordinates. Under twisted rotations the least stationary size is $2^{N-1}$. How many rows and columns do we need if we allow ourselves to take powers? We will see that size 4 always works. In fact, making 2 coordinates equal can bring the answer down to 2, without changing the stationary size at all.

We use $G=O_N,U_N$ and the corresponding twist $\bar G$, with $N\geq2$. Let $E$ be the span of a nonempty list of unit vectors, real in the orthogonal case and complex in the unitary case. Write $s$ for the number of coordinates which are nonzero somewhere on $E$. On the orbit $B_E$ the balance conditions are
\[
 tr\,\pi((u\xi)_i)=0\qquad(\xi\in E,\ 1\leq i\leq N).
\]
Indeed the Haar values vanish by the sign change $u\to-u$. It suffices to impose the conditions for the original list. We take all such matrix points of size $K$ together, with the model given by evaluation on this compact parameter space.

The first ingredient is a multiplication property of the Clifford evaluations. Keep both full families of Clifford generators, denoting by $\pi_g$ the representation $u_{ij}\to g_{ij}c_id_j$ for $g\in G$. We can use these evaluations at the full level as well. To see the point, take 2 independent copies of a family of Clifford generators. The symmetries $c_i\otimes c'_i$ commute, and every sign pattern occurs since every nonempty product has Clifford trace zero.

\begin{lem}\label{cliffeval}
The family $(\pi_g)_{g\in G}$ is faithful on the full algebra of $\bar G$. For an invariant polynomial $*$-subalgebra $\mathcal C\subset Pol(\bar G)$ put
\[
 L=\{g\in G\mid \pi_g(f)=\varepsilon(f)1\text{ for all }f\in\mathcal C\}.
\]
Then $L$ is closed under multiplication, and $L=G$ implies $\mathcal C=\mathbb C1$.
\end{lem}
\begin{proof}
Twist a second time. The entries $u_{ij}c'_id'_j$ commute with one another and their adjoints, and form an ordinary orthogonal or unitary matrix, by cancellation of the signs in \cite{p078}. Hence we have a representation of $C(G)$ with these entries. Applying it to the function $g\to\pi_g(f)$ gives on generators
\[
 u_{ij}\to u_{ij}(c'_i c_i)(d'_j d_j),
\]
where the different Clifford families commute. On the common positive eigenspace of the paired symmetries we recover the original generators. This proves faithfulness. In particular the full and reduced norms agree here, since the integrated Clifford trace is faithful on the image and gives Haar.

For $g,h\in L$ invariance gives $(\pi_g\otimes\pi_h)\Delta(f)=\varepsilon(f)1$ on $\mathcal C$. Now the image of $u_{ij}$ under this product representation is
\[
 \sum_k g_{ik}h_{kj}c_i(d_k c'_k)d'_j .
\]
Keep the outside Clifford factors and restrict the middle factors to the common positive eigenspace of $d_k c'_k$. This gives exactly $\pi_{gh}$, with the outside generators $c_i,d'_j$. The last assertion follows by faithfulness.
\end{proof}

A monomial matrix will mean an ordinary permutation matrix with signs or phases on its nonzero entries. The monomial matrices in $G$, together with the ordinary real rotations in any one coordinate plane, generate $G$. Indeed permutations give the other planes, and in the unitary case diagonal phases make the entries real at each step of elimination.

\begin{thm}\label{twistuniversal}
The least size of a relatively inner faithful universal balanced model of $B_E$ is
\[
 \begin{cases}
 2 &\text{if }s\leq2\text{ or }|\xi_i|=|\xi_j|\text{ for all }\xi\in E
       \text{ for some }i\ne j,\\
 4 &\text{otherwise}.
 \end{cases}
\]
In particular, for one vector a repeated absolute value counts even when the value is zero.
\end{thm}
\begin{proof}
Size 1 is impossible by the sphere relation. Let $\mathcal C$ be an invariant polynomial $*$-subalgebra in the orbit on which the universal model agrees with the counit. Every monomial point paired with its opposite gives a balanced point of size 2, and at size 4 we can repeat the pair. Thus $\mathcal C$ takes its counit values at every monomial point. For a monomial $g$ the nonzero entries in $\pi_g(u)$ are multiples of commuting symmetries, so each summand is itself a monomial point. Hence the set $L$ in Lemma \ref{cliffeval} contains the monomial matrices.

Let $h$ be a real rotation in a coordinate plane. In $\pi_h$ the entries off this plane are zero except for the remaining diagonal symmetries. These commute with the plane algebra. On the plane the entries lie in the algebra generated by all products of one of the 2 left generators with one of the 2 right generators. This is the algebra $M_2\oplus M_2$ of \cite{p082}. The full evaluation therefore splits into representations of size 2, allowing repetitions. Each of the 4 plane products has trace zero on each block since it anticommutes with the product obtained by changing its row index.

Pair each block with its opposite, meaning the representation obtained by replacing $u$ by $-u$. This gives balanced points of size 4. Thus $h\in L$ at size 4, proving the general upper bound. When $s\leq2$ we can take a plane containing the support. Its blocks are already balanced on the orbit, so size 2 works.

Suppose now that $|\xi_i|=|\xi_j|$ on $E$. The 2 coordinate functionals on $E$ have the same kernel and differ by a fixed sign or phase if nonzero. After diagonal conjugation we may therefore assume $\xi_i=\xi_j$ on $E$. For any real rotation $h$ in this plane let $\alpha_h$ fix the left Clifford generators and rotate the right ones by $d_k\to\sum_l h_{kl}d_l$. Then
\[
 \pi_h((u\xi)_k)=c_k\sum_l h_{kl}\xi_l d_l
 =\alpha_h(\pi_1((u\xi)_k)).
\]
Thus $\pi_h=\alpha_h\pi_1$ on the whole orbit. Since $1\in L$, we have $h\in L$ already at size 2. This proves the first case.

It remains to exclude sizes 2 and 3 when $s\geq3$ and no pair has equal absolute values throughout $E$. We may choose a unit vector $\xi\in E$ of support $s$ with all $N$ absolute values distinct. Indeed the unwanted equalities and the vanishings on the support form a finite union of proper real algebraic subsets of $E$. Restriction of a relatively inner faithful model to an invariant subalgebra is relatively inner faithful. We can therefore work with $B_\xi$ alone, with $s=N$ or $N-1$. By \cite{p078} this is the algebra of the first $s$ columns after reordering.

We claim that every balanced point of size at most 3 on this orbit is a sum of characters. By Proposition \ref{components} the only possible nonlinear summand has size 2. In the component description there, a component with $k$ rows has
\[
 k-1\leq s_C\leq k .
\]
Indeed the complex row vectors on those rows have rank at least $k-1$, since at most one column was deleted. They span the complexification of their real component space, since all the rows together span $\mathbb C^s$ and distinct components are orthogonal. This gives both bounds.

The dimension formula now forces exactly one component of 2 rows, say $i,j$, and all remaining active rows are singletons. Both coordinates on the pair have trace zero since conjugation by $c_ic_j$ changes their signs, and this product belongs to the evaluated algebra. Every active singleton gives a nonzero scalar in the irreducible summand, its coordinate being central and a nonzero multiple of a unitary. There is at least one such singleton since $s\geq3$. Hence this summand alone is not balanced. Adding a character cannot help, since the character would have to vanish in both rows $i,j$. Indeed every character of the frame is a monomial restriction, by anticommutation in rows and columns and the column norms, and can vanish on at most one coordinate of $u\xi$.

Finally all monomial points agree with the counit on the invariant algebra generated by the entries of the column
\[
 b_{iklm}=\sum_{j=1}^N u_{ij}u_{kj}^*u_{lj}u_{mj}^* .
\]
This is a column for the alternating tensor product of length 4. If the last column of $u$ is missing, its pair products are still available by subtracting the first $N-1$ pair products from the row orthogonality relations. The column is nonconstant since $\pi_g(b_{iiii})=\sum_j|g_{ij}|^4$ varies with $g$. This excludes both smaller sizes.
\end{proof}

For stationarity we can make the comparison with the stabilizer quotient as well. On $A_E$ we impose exactly the same trace equations on the entries of $u\xi$ for $\xi\in E$, without prescribing the traces of any additional generators of the quotient.

\begin{thm}\label{twistubalstat}
The universal balanced model is stationary precisely at the positive multiples of $2^{\lfloor(N+s-1)/2\rfloor}$ on both $B_E$ and $A_E$, with one exception. On the orbit of a flat real line under $\bar O_N$ the stationary balanced sizes are precisely the even ones.
\end{thm}
\begin{proof}
Use the Clifford blocks for the first $s$ columns as in Theorems \ref{twistedstationary} and \ref{twistedquotient}. Each $c_i d_j$ has trace zero in each block, by anticommutation with $c_k d_j$ for $k\ne i$. Thus these are balanced models, and their measures push forward to the universal parameter spaces, also after repetition. Necessity follows from the stationary sizes for lists of vectors. On the ordinary cube each coordinate has values $\pm1/\sqrt N$, so balance forces even size. Pairing every vertex with its opposite and using the uniform law gives size 2.
\end{proof}

For instance, take $N\geq3$ and a vector with distinct positive coordinates. The universal balanced model first recovers the integral by convolution at size 4 and by direct averaging at size $2^{N-1}$. Making just 2 entries equal reduces the first size to 2 while leaving the second unchanged.

\end{document}